\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Convex Layers and Inner Orientation in Erdos-Szekeres Configurations in Dimensions Four and Five},pdfauthor={Junho Yeo}}
\displaywidowpenalty=\widowpenalty
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\conv}{conv}\DeclareMathOperator{\ext}{ext}\DeclareMathOperator{\cl}{cl}\DeclareMathOperator{\aff}{aff}

\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\Es}{Erd\H{o}s--Szekeres}
\begin{document}
\title[Convex layers and inner orientation]{Convex Layers and Inner Orientation\\
in Erd\H{o}s--Szekeres Configurations\\
in Dimensions Four and Five}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\renewcommand{\urladdrname}{\textit{ORCID}}
\urladdr{\href{https://orcid.org/0009-0005-7827-6941}{0009-0005-7827-6941}}
\date{21 December 2026\quad $\cdot$\quad Version 5}
\begin{abstract}
Let $d=4$ or $5$. In a general-position configuration in $\R^d$ with simplex hull and no $d+4$ points in convex position, the labeled convex closure determines the orientation of every inner $(d+1)$-tuple relative to the hull. The conclusion holds even for nongeneric realizations of the same closure. We restrict to the hull and one inner tuple, then use a determinant cocycle to track the labels that remain nonvertices after hull deletions. In dimension five the proof ends with a counting argument. In dimension four a reversal would force two different single-vertex deletions from the hull to leave the same two nonvertices. A finite sign test then excludes the reversal. Both branches of the common proof are formalized in Lean.

For twelve points in general position, the avoidance hypothesis alone forces a simplex hull. The attainable layer profiles are $(5,7)$ and $(5,6,1)$ in dimension four and $(6,6)$ in dimension five. In dimension four even one convex eight-set can invalidate reconstruction on ten labels. For each four-dimensional profile and each $k=1,2,3$, we exhibit a pair of realizations of the same closure differing in just one sign, on a tuple with $k$ hull vertices. For three specific four-dimensional closures, the numbers of uniform order types up to relabeling and global reversal are $630$, $60$ and $144$. We also formalize the four-dimensional layer classification and these counts in Lean.
\end{abstract}
\maketitle
\raggedbottom

\section{The extremal question}
Twelve points in general position can avoid eight in convex position in $\R^4$, or nine in convex position in $\R^5$. In either case thirteen points cannot. At twelve, what can one reconstruct from the information that a point lies in the convex hull of a specified subset? We determine the possible convex layers and recover the orientations of all inner simplices relative to the hull. A different question is how much freedom remains on simplices that use both kinds of points. In dimension four we answer it for three individual closures by counting all compatible uniform order types up to relabeling and global reversal.

Call a finite set in $\R^d$ \emph{in general position} if every subset of at most $d+1$ points is affinely independent. A set is in \emph{convex position} if no point lies in the convex hull of the others. We call an eight-point subset in convex position a \emph{convex octet}. We do not require its convex hull to be empty of other points. Write $\ext P$ for the vertices of $\conv P$. The \emph{layer profile} records the numbers of vertices removed when we repeatedly delete $\ext P$ simultaneously, stopping at the empty set.

Let $g^{(d)}(k)$ be the least cardinality forcing $k$ points in convex position in a general-position set in $\R^d$. Scheucher~\cite[Theorem~2, p.~2:4]{Sch23} proved the upper bounds $g^{(4)}(8)\le13$ and $g^{(5)}(9)\le13$ by a satisfiability computation. In dimension four, Bhattacharjee and Bhattacharya~\cite[accompanying paper, Theorem~A and p.~3]{BB26} gave an eleven-point construction with profile $(6,5)$. Tanaka~\cite{Tanaka26} gave twelve-point constructions in both dimensions. Thus the two numerical thresholds are known. For the classical range of exact values and related open questions, see Morris and Soltan~\cite{MS00,MS16}. For brevity we reserve the unqualified term \emph{extremal configuration} for twelve points in general position in $\R^4$ without a convex octet.

\begin{theorem}[Layer classification, computer-assisted]\label{thm:main}
Every extremal configuration has a simplex as its convex hull. The attainable layer profiles are exactly
\[\boxed{(5,7)\qquad\text{and}\qquad(5,6,1).}\]
\end{theorem}

The conclusion about the hull fails at eleven points, as the construction of Bhattacharjee and Bhattacharya shows. Two exclusions require separate arguments. For a hypothetical six-vertex hull, an elementary argument forces the other six points into convex position. Their relative position to the hull gives twenty candidate arrays from necessary tests. Both choices of relative orientation have to be considered. Of the forty Boolean instances, thirty-nine are refuted directly. In the last, a short determinant argument rules out a partial sign pattern. Adding its negation yields a checked refutation. Even with a simplex hull one must still rule out two points strictly inside a second simplex. A supporting-face argument and a distinct refutation exclude $(5,5,2)$.

In dimension five the corresponding layer argument is short. If seven of the twelve points were vertices, the remaining five would span a hyperplane with at least four of the seven on one side. These four remain vertices, and the five span a supporting simplex in the resulting nine-set. This contradicts avoidance. There must therefore be exactly six vertices; the remaining six points are affinely independent. Thus the only profile is $(6,6)$.

\paragraph{Reconstruction.}
For a finite labeled set of distinct points $P=(p_i)_{i\in E}$, its \emph{convex closure} is $\cl_P(A)=\{i:p_i\in\conv\{p_j:j\in A\}\}$, for $A\subseteq E$. This gives a finite convex geometry~\cite{EJ85}. For an ordered $(d+1)$-tuple $S$, write $[S]_P$ for the determinant of the rows $(1,p_i)$ in that order and $\chi_P(S)$ for its sign. The \emph{order type} records all these signs. If the hull is a simplex, fix an ordering $H$ of its vertices. Reflection reverses both $\chi_P(H)$ and $\chi_P(S)$, so it preserves their product. We call this product the \emph{normalized sign} of $S$.

\begin{theorem}[Inner orientation in dimensions four and five]\label{thm:unified}
Let $d\in\{4,5\}$ and let the label set be the disjoint union of two ordered lists $H,F$, each of length $d+1$. Let $P$ be in general position in $\R^d$, with the points of $F$ strictly inside the simplex on $H$. Suppose that no $d+4$ labels are in convex position. For every configuration $Q$ in $\R^d$ with $\cl_Q=\cl_P$,
\[
  \chi_P(H)\chi_P(F)=\chi_Q(H)\chi_Q(F)\ne 0 .
\]
No general-position hypothesis is imposed on $Q$.
\end{theorem}

We do not assume that a deformation preserving the closure joins $P$ to $Q$. In Section~\ref{sec:unified} we compare the two realizations using a determinant cocycle. After a set of hull labels is deleted, record which inner labels still lie in the convex hull of the other remaining points. These lists depend only on the closure. A reversal of the normalized sign would force both a covering condition on the lists and a restriction on pairs of equal lists. In dimension five these conditions contradict one another by counting. In dimension four the argument identifies two hull deletions with the same two-element list. In Section~\ref{sec:polar} we use their omission constraints to obtain a finite contradiction.

The five-dimensional result applies directly to the two layers just described. In either dimension we may restrict to the hull and any $d+1$ nonvertices: the closure of a retained subset is its original closure intersected with the retained labels. In dimension four this lets us choose any five of the seven nonvertices.

\begin{theorem}[Four-dimensional inner reconstruction, computer-assisted]\label{thm:inner}
Let $P$ be in general position in $\R^4$ with no convex octet. Let $H$ be an ordered list of all five vertices of its simplex hull. If $Q$ is any realization in $\R^4$ on the same labels with $\cl_Q=\cl_P$, then for every ordered five-tuple $F$ of distinct labels outside $H$,
\[
 \chi_P(H)\chi_P(F)=\chi_Q(H)\chi_Q(F).
\]
For each such $F$, both determinants in the second product are nonzero. We do not assume general position for $Q$.
\end{theorem}
\begin{proof}
Restrict both configurations to $H\cup F$. General position and avoidance pass to the restriction of $P$, so Theorem~\ref{thm:unified} applies.
\end{proof}

For an extremal configuration the theorem fixes all $\binom75=21$ inner signs once the hull sign is fixed. The simplex condition also fixes orientations involving four or five hull labels. We will show that the dividing line is exact: in both profiles, for each of the other three possible numbers of outer labels there are two configurations with the same closure differing on a single bracket of that kind.

\paragraph{Order types over a closure.}
We count the \emph{fiber} of a labeled closure in $\R^4$: the \emph{uniform} order types of its general-position realizations, up to relabeling and global reversal. We normalize the sign of the ordered hull to be positive unless stated otherwise. Incidence invariants distinguish all labels within each of the three fibers below, so no two normalized words counted there become equivalent under relabeling. Nongeneric realizations do not enter these counts. When some labels move and the rest are fixed, a \emph{chamber} in a specified domain of positions is a connected component of its general-position locus in the relative topology. In the full-dimensional domains used below two distinct chambers are adjacent if their closures share a wall of codimension one in the interior of the domain. A contact of higher codimension alone does not give adjacency.

\begin{theorem}[Three fibers, computer-assisted]\label{thm:fib}
There are extremal convex closures with the following properties.
\begin{enumerate}
\item Two closures of profile $(5,7)$ have exactly $630$ and $60$ realizable order types. Within each, after normalization, every orientation on either layer and on the ten labels left by deleting two specified hull vertices is fixed.
\item One closure of profile $(5,6,1)$ has exactly $144$ realizable order types. All $144$ can be obtained by fixing the same ten points and varying the other two independently over lists of six and twenty-four positions. Of $180$ normalized sign vectors satisfying the uniform three-term and rooted-circuit conditions, precisely $36$ are nonrealizable.
\item In the latter closure, the maximum number of uniform order types attainable with eleven points fixed, taken over all general-position starting realizations and all choices of moving label, is $30$. With the same moving label and the same initial labeled order type, two choices of coordinates give $3$ and $30$ chambers, respectively.
\end{enumerate}
\end{theorem}

Adaricheva and Wild~\cite[Proposition~4.5, Corollary~4.6 and Theorem~6.3 in the preprint]{AW} show that a planar convex geometry can have many order types, but that specifying the outer cyclic order determines the type up to weak equivalence. In our four-dimensional setting the outer order determines the inner order given the closure, but there can still be considerable freedom on mixed tuples. The examples below give a lower bound of $4{,}975$ inequivalent uniform order types across the two profiles, not a classification of all order types.

\paragraph{Verification.}
The common argument uses a finite refutation only in dimension four. There is also a second proof of Theorem~\ref{thm:unified} by separate finite refutations in the two dimensions. Section~\ref{sec:inner} gives the four-dimensional argument, including a second proof of Theorem~\ref{thm:inner}. For these refutations and the layer classification, the Lean development starts from real affine geometry. It derives the clauses from a hypothetical counterexample and checks the derivation of the empty clause from those same clauses. Section~\ref{sec:scope} identifies the Lean declarations for both proofs and describes the additional computational checks.

\section{Six marked vertices}
The supporting argument below has a precedent in Bisztriczky and Soltan~\cite[proof of Theorem~4, pp.~36--37, and Theorem~6, Case~1(a), p.~38]{BS94}. Their general theorem has a range restriction that does not cover our four-dimensional octet problem.
\begin{lemma}[Supporting simplex]\label{lem:sup}
Let $J$ consist of $d$ labels of a general-position set $P\subset\R^d$. If $A\subset P$ lies strictly on one side of $\aff J$, then the labels in $J$ are vertices of $\conv(J\cup A)$. In particular, if $A\subseteq\ext P$, then $J\cup A$ is in convex position.
\end{lemma}
\begin{proof}
Any convex combination on the hyperplane uses only points of $J$. The points in $J$ are affinely independent, and a global vertex remains a vertex in any subset containing it.
\end{proof}
Thus if $k\ge d+2$ and $P$ avoids a convex $k$-set, $n=|P|\ge d+1$ and $h=|\ext P|$, then
\begin{equation}\label{eq:facet}
 \min(h,n-d)\le 2(k-d-1).
\end{equation}
Indeed, choose $J$ with as few vertices as possible; each open side contains at most $k-d-1$ vertices. For $(d,k,n)=(4,8,12)$, this gives $5\le h\le6$. With six vertices, every four nonvertices split the vertices three against three.

\begin{lemma}[Six rankings]\label{lem:es-rankings}
Let six rows each linearly order the same set of symbols.  Write $B_{ij}$
for the rows in which $i$ precedes $j$.  Suppose that $|B_{ij}|=3$
for every $i\ne j$.  If for each $j$ the sets $B_{ij}$, $i\ne j$, are
pairwise distinct, there are at most four symbols.
\end{lemma}
\begin{proof}
Restrict to any five symbols.  For distinct $i,j,k$, the number of rows
with $j$ between $i$ and $k$ is $|B_{ij}\mathbin{\triangle}B_{kj}|\ge2$.
The counts for the three possible middle symbols sum to six; hence
all equal two, and $|B_{ij}\cap B_{kj}|=2$.

Choose one row $x$, and let $j$ be its median symbol.  Exactly two of
the four sets $B_{ij}$ contain $x$; write them as $\{x,y,u\}$ and
$\{x,y,v\}$.  Each other set omits $x$ but meets both displayed sets
in two elements, so must equal $\{y,u,v\}$.  This contradicts distinctness.
\end{proof}

On five symbols, $B_{ij}\setminus B_{kj}$ consists of exactly one row, the row
with $i$ before $j$ before $k$.  Conversely, if each ordered triple is a
subsequence of exactly one row, each pair occurs in either order three
times and each such difference has size one.  On five symbols the two
conditions of the lemma thus characterize a perfect sequence covering
array $\operatorname{PSCA}(5,3,1)$.  Mathon and Tran van Trung~\cite{MT99} established nonexistence.
Na~\cite[Theorem~2.25 and Remark~2.26(2)]{Na21} gives the corrected proof;
see also Na, Jedwab and Li~\cite[p.~3 of the preprint]{NJL23}.
Gentle and Wanless~\cite[Section~2, p.~545]{GW} give a different proof.
Yuster~\cite[Proposition~3.4 in the preprint]{Yuster} determines the minimum multiplicity to be two.  The same comparison vectors, their intersection counts and the four-symbol bound appear in Bargachev's treatment of 3-restricted min-wise independence~\cite[Lemma~1, Definition~2 and Section~3]{Bargachev15}. The point here is to obtain the array hypotheses from the geometry.

There is an immediate case of the next proposition worth separating. Let $H$ be six specified vertices of a general-position set in $\R^d$ and $I$ a disjoint set of $d+2$ other points. If $H\cup I$ has at least seven vertices, take a vertex $x\in I$ and choose $d$ points $J\subset I\setminus\{x\}$. Four of the seven vertices in $H\cup\{x\}$ lie on the same side of $\aff J$. Together with $J$ they give a convex $(d+4)$-set using three or four points of $H$. This applies for every $d\ge6$. In dimension five the case left by this argument has exactly the six marked vertices and seven points inside their simplex.

\begin{proposition}[Marked vertices]\label{prop:marked}
Let $H$ be six vertices of a general-position point set in $\R^d$, and let $I$ be any $d+2$ other points. Suppose that no convex $(d+4)$-subset of $H\cup I$ uses exactly two, three or four labels of $H$. Then each of the two parts of the affine circuit on $I$ has size at most four, and the two sizes cannot be at least three and four, in either order. In particular $d\le4$.
\end{proposition}
\begin{proof}
Write $I=\{v_i:i\in L\}$, and let $\sum_i c_i(1,v_i)=0$ be its unique dependence up to scale. No $c_i$ vanishes. Denote the two sign classes by $A,B$. For each $x\in H$ write
\[
 (1,x)=\sum_i c_i t_i(x)(1,v_i).
\]
The vector $t(x)$ is determined up to a common shift. In the simplex obtained by omitting $v_j$, the $i$th barycentric coordinate of $x$ is $c_i(t_i(x)-t_j(x))$. Its zero hyperplane is spanned by the $d$ points $J_{ij}=I\setminus\{v_i,v_j\}$. General position excludes ties. Put
\[
 U_{ij}=\{x\in H:c_i(t_i(x)-t_j(x))>0\}.
\]
By Lemma~\ref{lem:sup}, each $U_{ij}$ has size three. For fixed $j$ they are distinct: if $U_{ij}=U_{kj}=T$, then in $(I\setminus\{v_j\})\cup T$ the sets $J_{ij}$ and $J_{kj}$ are both supporting simplices. Their vertices cover all of $I\setminus\{v_j\}$; the three remaining points are global vertices. This is a forbidden convex set. Ordering any one circuit part by decreasing $t_i(x)$ in the positive part, or increasing $t_i(x)$ in the negative part, now meets the hypotheses of Lemma~\ref{lem:es-rankings}. Each part has size at most four.

For $i\in A$, $j\in B$, the two omitted points lie on the same side of $\aff J_{ij}$, as one sees by evaluating a defining affine functional on the circuit. In particular $U_{ij}=U_{ji}$. Put $U_{ij}$ in the corresponding cell of an $A\times B$ array. Entries in the same row or column are distinct. Two cells in different rows and different columns will be called \emph{separated}. They cannot share two labels $x,y$: the two supporting simplices would expose all of $I$ in $I\cup\{x,y\}$. Thus separated entries intersect in at most one label and all entries are distinct.

Suppose one part has at least three labels and the other at least four. Transposing if necessary, take a $3\times4$ subarray. Its twelve distinct triples include a complementary pair, since the twenty triples of a six-set form ten complementary pairs. Choose a row containing neither of these two cells and a column containing neither. The triple at their intersection is separated from both. It therefore meets each of two complementary triples in at most one symbol, yet has size three. This contradiction completes the proof.
\end{proof}

\begin{corollary}\label{cor:5d}
Every thirteen points in general position in $\R^5$ contain nine in convex position. In four dimensions, if an extremal configuration has six vertices then the remaining six points are in convex position.
\end{corollary}
\begin{proof}
In five dimensions choose any six vertices and take the remaining seven as $I$. In four dimensions a nonconvex six-set has circuit partition $1+5$: by general position the nonvertex lies strictly inside the simplex on the other five. Both cases contradict Proposition~\ref{prop:marked}.
\end{proof}
The first assertion recovers Scheucher's bound for convex subsets~\cite{Sch23} by an elementary argument. It does not prove his stronger bound for empty polytopes. The second assertion rules out $(6,5,1)$.

\begin{corollary}[Counting marked witnesses]\label{cor:count}
For any $H,I$ as in Proposition~\ref{prop:marked}, now \emph{without} the hypothesis excluding convex witnesses, let the circuit parts have sizes $a,b$. Write $N_j$ for the number of convex $(d+4)$-subsets of $H\cup I$ containing exactly $j$ marked vertices. With $u_+=\max\{u,0\}$,
\[
 N_3+N_4\ge (a-4)_++(b-4)_+.
\]
\end{corollary}
\begin{proof}
Assign to each witness counted by $N_3$ the unique label of $I$ it omits. To each witness counted by $N_4$ assign the lesser of its two omitted labels in a fixed order. Suppose five labels in one circuit part receive no assignment. If a comparison on two of these labels is unbalanced, four marked vertices on the same side give a witness omitting precisely those two labels. Otherwise Lemma~\ref{lem:es-rankings} gives a repeated triple at an omitted label among the five, hence a witness counted by $N_3$ assigning that label. Both possibilities are contradictions. Thus at most four labels in each part receive no assignment. Distinct assigned labels require distinct witnesses.
\end{proof}
\section{The remaining layer obstructions}\label{sec:cert}

Every remainder of at least five points spans $\R^4$ and therefore has at least five vertices. Every subset has at most seven, as any eight vertices would form a convex octet. A remainder of fewer than five labels is affinely independent. Thus the initial possibilities are $(7,5)$, $(6,6)$, $(6,5,1)$, $(5,7)$, $(5,6,1)$ and $(5,5,2)$. Equation~\eqref{eq:facet} and Corollary~\ref{cor:5d} leave two exclusions to prove.

\subsection{The common sign tests}

Number the points $0,\ldots,11$. Write $[i_1\dots i_5]$ for the determinant with rows $(1,p_{i_j})$ in the indicated order. A \emph{bracket index} is the position, starting at one, of an increasing five-set in lexicographic order. A positive literal on a bracket variable asserts a positive determinant; a negative one asserts a negative determinant. The two layer obstructions use the same dictionary of $\binom{12}{5}=792$ signs, with different choices of label order. We explain why a real counterexample satisfies one of the encoded formulas. Completeness in the other direction is unnecessary.

\paragraph{Quadratic relations.} For a triple $T$ and $a<b<c<d$ outside $T$, use the identity
\begin{equation}\label{eq:gp}
 [Tab][Tcd]-[Tac][Tbd]+[Tad][Tbc]=0.
\end{equation}
It follows, for example, by projecting the last two vectors in each bracket to the quotient by the span of the homogeneous rows in $T$. Sorting inside both brackets of a product introduces the same overall sign in all three products. General position makes the terms nonzero. The three signed terms cannot have the same sign. For each of the $\binom{12}3\binom94=27{,}720$ tests, either common sign and two choices for the first factor of each product give $2\cdot 2^3=16$ forbidden assignments out of $64$.

\paragraph{Roots.} The two rooted encodings use the following rule. For $S=\{s_0<\dots<s_5\}$ the alternating minors $L_j=(-1)^j[S\setminus\{s_j\}]$ are dependence coefficients. Both signs must occur. The point $s_j$ is a \emph{root} of $S$ if it is in the interior of the simplex on the other five points. This holds exactly when $L_j$ has the unique sign of its kind. Negate that coefficient. The root condition now says the six modified signs are constant. Two clauses force a root variable when all are positive or all negative; ten ternary clauses require agreement with the first sign when the variable holds. For an inadmissible root the two constant patterns are simply forbidden. We impose the prescribed hull and require each octet to contain a rooted six-set, including its root. This last condition is equivalent to nonconvexity by Carath\'eodory's theorem and general position.

\subsection{Exclusion of two convex hexads}\label{sec:hexads}

Suppose the two layers are $H=\{0,\ldots,5\}$ and $I=\{6,\ldots,11\}$. Normalize $[01234]>0$ by reversing the global orientation if necessary. No label of $H$ can be a root, nor can any point be a root of $I$. Each point of $I$ is in a simplex spanned by five points of $H$. For every four labels $J\subset I$ the six signs $[Jx]$, $x\in H$, split three against three. We forbid four equal signs of either kind. The resulting common formula has $792+2{,}766=3{,}558$ variables and
\[
 1+16\cdot27{,}720+14\cdot924+10\cdot2{,}766+6+495+450=485{,}068
\]
clauses, in the order of the sign normalization, quadratic tests, circuit tests, root implications, hull, octets and side bounds.

\paragraph{Coverage by comparison arrays.}
Apply Proposition~\ref{prop:marked} to $H,I$. Index the inner labels temporarily by $i=0,\ldots,5$, with actual point label $6+i$. Order them so the positive circuit part has size $a=2$ or $3$ and comes first. The $a\times(6-a)$ array of outer triples $U_{ij}$ has distinct entries, and separated cells meet in at most one symbol. For each outer label $x$, membership in the cells is consistent with some strict order on the six values $t_i(x)$. The unrecorded comparisons within each part must also be balanced, and for every fixed $j$ the five sets $U_{ij}$ must be distinct.

Here is the complete enumeration rule. Fill one cell at a time with a triple of six symbols. Discard a repetition, a forbidden separated intersection or an incidence history that leaves no compatible order for some $x$ among the $720$ permutations. After each step keep one representative for each multiset of the six incidence histories. This quotient is exact because two partial fillings with the same multiset differ by a permutation of $H$, and all extension tests respect that permutation. On complete grids take the quotient by the row and column groups, also allowing transposition in the square case. Indeed changing the sign of the dependence and reversing the rankings preserves the coefficient tests. Fill each remaining within-part comparison by a triple and its reverse by its complement, retaining the order and distinctness tests. A grid survives if at least one completion works.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Inner split & Modulo $H$ & Modulo axes too & Completable & Signed cases\\\midrule
$2+4$ & 1,145 &35 &17 &34\\
$3+3$ &44&3&3&6\\\bottomrule
\end{tabular}
\end{center}
A second enumeration in the companion delays the order tests until after the two symmetry quotients. It reaches the same twenty grids. The formal proof instead discards partial grids by certified lexicographic improvements under the permitted relabelings. Of $35+3$ terminal forms, it excludes $18$ of shape $2\times4$ by the necessary within-part comparisons. What matters is coverage of every geometric counterexample by the twenty retained grids, not realizability of the individual grids.

After relabeling and global normalization, the signs on the inner five-sets omitting $j$ have the form $\alpha(-1)^j\operatorname{sgn}(c_j)$, with $\alpha\in\{+1,-1\}$. We test both values. For $i$ in the first part and $j$ in the second we have $i<j$. The sign on the bracket listing $x$ first and then $I$ minus inner indices $i,j$ equals the sign on $I$ minus $j$, multiplied by $(-1)^i$ and by $+1$ if $x\in U_{ij}$ or $-1$ otherwise. This is Cramer's rule with $x$ moved from slot $i$ to the front. Hence each grid supplies $6+6a(6-a)$ unit clauses. No independent sorting requirement is imposed on $H$.

\paragraph{The exceptional grid.} Thirty-nine standalone formulas have checked refutations. In the remaining grid, $\alpha=-1$ and the triples, with rows and columns in the indicated inner~order,~are
\[
\begin{pmatrix}
024&015&014\\023&123&134\\245&125&345
\end{pmatrix}.
\]
The sign constraints alone have solutions. We add one clause, the negation of a particular partial assignment to 48 brackets. We now give its geometric justification, a biquadratic final polynomial in the sense of~\cite{BS89,BR90,FMNR09}.

In this paragraph and Table~\ref{tab:gp}, abbreviate $10$ and $11$ by $A$ and $B$, and let $D(S)$ denote the absolute bracket of a five-set. For a triple $T$ disjoint from $\{9,A,B\}$ put
\[
 R(T)=\frac{D(T9B)}{D(T9A)},\qquad
 \sigma=(0\;3\;5)(1\;2\;4)(6\;7\;8)(9\;B\;A).
\]
The forbidden partial assignment is the union of the signs in Table~\ref{tab:gp}. In each row the signed term of exceptional sign in~\eqref{eq:gp} has magnitude equal to the sum of the other two magnitudes. It therefore strictly dominates the indicated smaller product. The first row of each group gives one step in
\begin{equation}\label{eq:chain}
 R(124)>R(146)>R(046)>R(068)>R(678).
\end{equation}
The second and third rows give the images of the step under $\sigma$ and $\sigma^2$, acting on \emph{all} symbols including $9,A,B$. These are separately tested inequalities, not an assumption of symmetry of a realization. Each endpoint triple is fixed setwise. At either endpoint the three ratios multiply to one. Multiplying the chains gives $1>1$, the required contradiction.

\begin{table}[tb]
\caption{The twelve comparisons. Six signs refer to \emph{sorted} brackets for $T$ with $ab,cd,ac,bd,ad,bc$ appended, respectively. Term signs use sorted brackets, including the minus in~\eqref{eq:gp} and omitting the common permutation sign. The final columns give the two one-based indices of each absolute product. The six-sign column specifies 48 distinct brackets.}\label{tab:gp}
\small
\begin{tabular}{@{}ccccrr@{}}
\toprule
$T$&$abcd$&Six signs&Term signs&Larger pair&Smaller pair\\\midrule
149 & 26AB & ${+}\,{+}\,{-}\,{+}\,{+}\,{-}$ & ${+}\,{+}\,{-}$ & 378,493 & 377,494 \\
12B & 479A & ${+}\,{-}\,{+}\,{+}\,{-}\,{-}$ & ${-}\,{-}\,{+}$ & 379,409 & 378,410 \\
24A & 189B & ${+}\,{-}\,{-}\,{+}\,{-}\,{+}$ & ${-}\,{+}\,{-}$ & 377,630 & 379,628 \\
\addlinespace
469 & 01AB & ${-}\,{-}\,{+}\,{+}\,{-}\,{-}$ & ${+}\,{-}\,{+}$ & 494,283 & 493,284 \\
17B & 239A & ${+}\,{-}\,{-}\,{-}\,{+}\,{+}$ & ${-}\,{-}\,{+}$ & 410,465 & 409,466 \\
28A & 459B & ${+}\,{-}\,{+}\,{-}\,{+}\,{-}$ & ${-}\,{+}\,{-}$ & 628,650 & 630,648 \\
\addlinespace
069 & 48AB & ${-}\,{+}\,{+}\,{+}\,{-}\,{-}$ & ${-}\,{-}\,{+}$ & 284,322 & 283,323 \\
37B & 169A & ${-}\,{+}\,{+}\,{+}\,{-}\,{-}$ & ${-}\,{-}\,{+}$ & 466,726 & 465,727 \\
58A & 279B & ${-}\,{+}\,{-}\,{+}\,{-}\,{+}$ & ${-}\,{+}\,{-}$ & 648,784 & 650,782 \\
\addlinespace
689 & 07AB & ${+}\,{+}\,{-}\,{+}\,{+}\,{-}$ & ${+}\,{+}\,{-}$ & 323,787 & 322,788 \\
67B & 389A & ${+}\,{-}\,{-}\,{-}\,{+}\,{+}$ & ${-}\,{-}\,{+}$ & 727,788 & 726,789 \\
78A & 569B & ${+}\,{-}\,{+}\,{-}\,{+}\,{-}$ & ${-}\,{+}\,{-}$ & 782,789 & 784,787 \\
\bottomrule
\end{tabular}
\end{table}

For example, the first row gives
\[
 D(1249B)D(1469A)>D(1249A)D(1469B).
\]
Dividing by $D(1249A)D(1469A)>0$ gives the first step of~\eqref{eq:chain}. The other steps use the same cancellation.

The exceptional grid with this one necessary 48-literal clause is refuted as well. Thus every Boolean solution of the original grid conditions would have to carry the excluded 48 signs. The supplementary \file{normalized-4096/} check gives explicit solutions of a further restriction before the clause is added; it does not count all solutions of the grid. Thus no real extremal configuration has profile $(6,6)$. In particular the affirmative answer to the simplex-hull question does not depend on the next subsection.

\subsection{Excluding two points inside the second simplex}\label{sec:552}

If the profile were $(5,5,2)$, the five outer vertices would be disjoint from a simplex on the next five vertices and two points strictly inside it. The five-marked-vertex proposition in Appendix~\ref{sec:project}, with $d=4$ and $C=\varnothing$, gives a convex octet. This is the projection argument used in the Lean proof. It does not require the simplex on the second layer to lie inside the convex hull of the five marks.

Here is an independent encoding using the two nested simplices. Label the layers $H=\{0,\ldots,4\}$, $K=\{5,\ldots,9\}$ and $\{p,q\}=\{10,11\}$. Set $I=K\cup\{p,q\}$. Write $p_i,q_i$ for their positive barycentric coordinates with respect to $K$. Order $K$ by increasing $p_i/q_i$. Equality would make the bracket on $p,q$ and the other three vertices vanish. Normalize only the orientation of $K$ to be positive. All $21$ signs on $I$ are now fixed. A single replacement has positive coefficient before sorting. For two omitted indices $i<j$ the relevant factor is $p_iq_j-p_jq_i<0$. Equivalently one can use the identity matrix with the two rows $(1,2,3,4,5)$ and $(1,1,1,1,1)$ appended; their positive rescaling is immaterial.

Sort $H$ by weak lexicographic order of the 35-bit rows $(\operatorname{sgn}[xJ])_{J\in\binom I4}$, negative first. Columns are in decreasing order of $|J\cap K|$, then lexicographic. The rows depend on no other outer label. Ties are allowed. On each adjacent pair of rows, given equality of the preceding prefix, forbid $(1,0)$ and require the next equality flag when the current bits agree. Exact prefix equality is a permissible choice of flags. This adds no symmetry restriction on $K$ and no independent choice of sign for $H$.

Only the seven inner labels are permitted roots; a point of $K$ cannot be a root of a six-set entirely within $I$. Each point of $I$ is in the open simplex on $H$. No four points of $H$ lie strictly on the same side of a hyperplane through four points $J\subset I$. Finally, suppose $y\in I\setminus J$ and three points $T\subset H$ are all on the same side. The four labels of $J$ are extreme in $J\cup T\cup\{y\}$ by Lemma~\ref{lem:sup}. So are the three global vertices. Therefore $y$ must lie in a simplex on five of the seven others. We impose that disjunction conditionally on the three outer signs, since $[Jy]$ is fixed.

The formula has $792+3{,}204+140=4{,}136$ variables. Its $490{,}839$ clauses comprise $443{,}520$ quadratic clauses, $1{,}848$ acyclicity and $43{,}128$ root clauses, $495$ octet clauses, $21+7$ inner and hull units, $420$ lexicographic clauses, $350$ side bounds and $1{,}050$ conditional disjunctions. The standalone refutation checked against this formula excludes $(5,5,2)$.

\subsection{Attainment and proof of Theorem~\ref{thm:main}}

Tanaka's integer example~\cite{Tanaka26} has profile $(5,7)$. Table~\ref{tab:points} gives a three-layer configuration. To check either example, evaluate the $792$ integer determinants and test that none vanishes. On each six-set, record a root precisely when the cofactor signs have a singleton. For each of the $495$ octets check the presence of at least one recorded rooted six-set. In the current remainder the vertices are the labels which are roots of no six-set contained in that remainder. Repeating this step gives the layer profile. Both tests pass, with $251$ rooted sets for Tanaka and $257$ for Table~\ref{tab:points}.

\begin{table}[!t]
\caption{An extremal configuration with profile $(5,6,1)$. Label 7 is last because the rows are grouped by layer. This is a small-coordinate example, distinct from the three-layer seed used in Section~\ref{sec:three}.}\label{tab:points}
\small
\begin{tabular}{@{}rr rrrr@{}}\toprule
Layer&Label&$x_1$&$x_2$&$x_3$&$x_4$\\\midrule
1 & 0 & 0 & 3242 & 0 & 8741\\
1 & 1 & 12830 & 13142 & 217 & 9379\\
1 & 2 & 4024 & 9611 & 8195 & 446\\
1 & 3 & 11390 & 0 & 971 & 0\\
1 & 4 & 11325 & 1172 & 12162 & 11176\\
\midrule
2 & 5 & 7352 & 5277 & 4920 & 4810\\
2 & 6 & 8361 & 6134 & 4586 & 5733\\
2 & 8 & 11643 & 3622 & 917 & 2637\\
2 & 9 & 8499 & 4785 & 5324 & 4504\\
2 & 10 & 7367 & 5497 & 7999 & 5233\\
2 & 11 & 6273 & 5010 & 3677 & 6084\\
\midrule
3 & 7 & 8451 & 4946 & 5354 & 4484\\
\bottomrule\end{tabular}
\end{table}

The positive cases, together with the two checked exclusions and the supporting and ranking arguments, exhaust the possible profiles. This proves Theorem~\ref{thm:main}.\hfill$\square$

\section{Reconstruction by hull deletions}\label{sec:unified}

We prove Theorem~\ref{thm:unified} by comparing the two realizations
directly. A change of inner orientation would be detected on \emph{every}
facet of the inner simplex. We first locate the hull deletions that
can contribute to these tests. A second argument shows that certain
pairs of deletions with identical lists of nonvertices cannot all have
a common witness. In dimension five the facet tests force just such a
witness. In dimension four we obtain a more specific obstruction on ten
labels, to be excluded in Section~\ref{sec:polar}.

\subsection{Reduction to two realizations in general position}

Put $n=d+1$ and $V=H\sqcup F$, with $|H|=|F|=n$. We identify labels
with points when taking convex hulls. A \emph{support} of $i$ is a set
of other labels whose convex hull contains $i$. An inclusion-minimal
support is affinely independent and represents $i$ with all weights
positive: a dependence would allow us to vary the weights until one
vanishes. In the source, general position therefore makes every minimal
support an affine basis of size $n$. Minimality is a property of the
closure, so the same supports give strict interior containments in the
second realization. In particular, $H$ is still a simplex containing
every point of $F$ in its interior.

Suppose $F$ lies in a hyperplane in the second realization. At least
three hull labels lie in one closed halfspace bounded by it. In the
source these three labels together with $F$ contain a nonvertex by
avoidance, and this nonvertex belongs to $F$. Its minimal support
within the set remains a full-dimensional simplex in the second
realization. Its interior cannot meet the bounding hyperplane, a
contradiction. Thus both brackets under comparison are nonzero.

Every proper containment persists in a neighborhood of the second
realization, by its strict basis representation. Noncontainments persist
by strict separation. There are only finitely many tests. We can
therefore perturb to general position while preserving the closure
and the signs of both brackets, since the zero sets of the nontrivial
determinant polynomials have empty interior. It suffices to exclude a
\emph{reversal}: two general-position realizations of the same closure
with opposite normalized inner signs. We number these realizations
$0,1$, reserving $P,Q$ for sets of hull labels.

For $D\subseteq V$ define
\[
 Z(D)=\{i\in F:i\in\conv(V\setminus(D\cup\{i\}))\},\qquad
 Y_P=Z(P)\quad(P\subseteq H).
\]
Write $Y_h=Y_{\{h\}}$. We test even an $i$ that has itself been
deleted. These lists depend only on the closure and decrease under
further deletions. In fact
\begin{equation}\label{eq:ur-remove}
 U\subseteq Z(D)\quad\Longrightarrow\quad Z(D\cup U)=Z(D).
\end{equation}
Indeed the extreme points of $V\setminus D$ remain available and
represent every label in $Z(D)$. For a hull deletion $P$ the extreme
labels left are precisely $(H\setminus P)\cup(F\setminus Y_P)$.
Their number is at most $n+2$ by avoidance, so
\begin{equation}\label{eq:ur-size}
 |Y_P|\ge n-2-|P|.
\end{equation}

\subsection{A determinant cocycle}

Use the order $H,F$, numbering labels from zero. Write the homogeneous
vectors as columns in the basis of the ordered hull, so that their
matrix in each realization is $[\,\mathrm{Id}\mid M\,]$. Its columns
$b_i$ are barycentric coordinates. The entries of $M$ are positive,
its column sums are one, and $\det M=[F]/[H]$ by transposition and
change of basis. Thus $\operatorname{sgn}\det M$ is the normalized
sign of $F$.

Use two vertices $h^-,h^+$ for each $h\in H$ and one vertex $x^+$
for each $x\in F$. A face contains at most one copy of each label.
Write $\sigma(P,Q,U)$ for the face fixing the hull labels of $P$
negatively, those of $Q$ positively, and the inner labels of $U$
positively.
Here $P,Q\subseteq H$ are disjoint and $U\subseteq F$. Its fixed set
is $D=P\cup Q\cup U$; the other labels are free. Give the face the
increasing order of its underlying labels, irrespective of sign. Use
augmented simplicial chains over $\R$: the empty face has degree $-1$,
and deleting the vertex in position $j$, starting at zero, has incidence
$(-1)^j$. The coboundary is $\delta f=f\partial$. Write $x*\sigma$
for the cone obtained by prepending $x$, zero on repetition. For an
inner label $x$ we always use its positive copy. Then
$\partial(x*\sigma)=\sigma-x*\partial\sigma$.

For $|D|=n+1$ put $T=V\setminus D$ in increasing order and let
$s_i=-1$ for $i\in P$, $s_i=1$ otherwise. Let $\epsilon$ be the common
sign of the numbers $s_i\det(b_T,b_i)$, $i\in D$, or zero if their
signs differ. Define the $n$-cochain
\begin{equation}\label{eq:ur-detector}
 f(\sigma)=(-1)^{\sum_{i\in D}i}\Bigl(\prod_{i\in D}s_i\Bigr)\epsilon,
\end{equation}
extending by orientation and linearity.

\begin{lemma}\label{lem:ur-cocycle}
The cochain $f$ satisfies $\delta f=0$.
\end{lemma}
\begin{proof}
Take a face with $n+2$ fixed labels $D$ and free set $T_0$. In the
two-dimensional quotient by the columns of $T_0$, the signed rays
have brackets
\[
 a_{ij}=s_i s_j\det(b_{T_0},b_i,b_j).
\]
They are nonzero for $i\ne j$. Let $\epsilon_i$ be the common sign
in row $i$ off the diagonal, or zero in the mixed case. The boundary
term deleting $i$ is
\[
 (-1)^{\sum_{j\in D}j+|T_0|}\Bigl(\prod_{j\in D}s_j\Bigr)\epsilon_i .
\]
Indeed sorting the appended free label $i$ crosses the elements of
$T_0$ after it. The numbers of preceding fixed and free labels add
to $i$, and the extra $s_i$ in $a_{ij}$ restores the missing factor
of the product.

There is at most one row of each strict sign by skew symmetry. If
row $i$ is positive, fix $b\ne i$ and choose $j\ne i$ maximizing
$a_{bj}/a_{ij}$. For $k\ne i,j$ the two-dimensional determinant
identity gives
\[
 a_{ib}a_{jk}=a_{ij}a_{bk}-a_{ik}a_{bj}\le0.
\]
Thus $a_{jk}<0$, and $a_{ji}<0$ as well. Negating the brackets gives
the converse. The two extreme rays therefore contribute opposite
signs whenever there is a contribution at all.
\end{proof}

Let $g=f_0-f_1$. The following three subcomplexes will control its
support:
\begin{equation}\label{eq:ur-zero}
 A:\ Y_P\not\subseteq U,\qquad
 B:\ Z(Q\cup U)\ne\varnothing,\qquad
 D_0:\ P=\varnothing\ \text{or}\ Q=\varnothing .
\end{equation}
Each condition persists on passing to a subface.

\begin{lemma}\label{lem:ur-eval}
The difference $g$ vanishes on $A\cup B\cup D_0$. The chain
\[
 z=\sum_{P\sqcup Q=H}(-1)^{|P|}\sigma(P,Q,\varnothing)
\]
is an $(n-1)$-cycle in $A\cup B$. For every $x\in F$,
\begin{equation}\label{eq:ur-evaluation}
 f(x*z)=(-1)^{\binom n2+n-1}\operatorname{sgn}\det M.
\end{equation}
In a reversal, $g(x*z)$ is consequently nonzero for every $x$.
\end{lemma}
\begin{proof}
A nonzero value of $f$ gives an affine function vanishing on $T$,
strictly negative on $P$ and strictly positive on $Q\cup U$: take
the determinant with last column variable, with the appropriate sign.
For $A$, a label in $Y_P\setminus U$ is free but is represented
without $P$. Its value must be positive, since a minimal support
cannot consist solely of the $n-1$ free labels. For $B$, a represented
inner label would similarly have negative value, impossible since
inner labels are free or positive. If $Q=\varnothing$, condition $B$
holds because all hull labels are available. If $P=\varnothing$,
all hull values are nonnegative and at least one is positive, so
all inner values are positive. Thus a nonzero contribution requires
$T$ to consist of $n-1$ hull labels. In that case the remaining hull
column fixes the common sign in both realizations, since each inner
column is a strictly positive combination of the hull columns.

In $\partial z$ the two completions at an omitted label cancel.
One of $P,Q$ has at least three elements, so the opposite list is
nonempty by~\eqref{eq:ur-size}. This puts every summand in $A\cup B$.
In $x*z$ the free set is $F\setminus\{x\}$. The sign at $x$ determines
exactly one sign assignment to the hull yielding a nonzero value.
The product of the $s_i$ cancels the coefficient in $z$. If $x$
has position $j$ in $F$, the cone contributes $(-1)^n$, the rank
sum in~\eqref{eq:ur-detector} is $\binom n2+n+j$, and restoring $x$
to its place in the inner determinant costs $n-1-j$ transpositions.
This gives~\eqref{eq:ur-evaluation}.
\end{proof}

\subsection{Acyclicity under omissions}\label{subsec:ur-omission}

All cohomology below uses the augmented complex. Call a complex
\emph{acyclic} if every cocycle is a coboundary, including in degree
$-1$. Cones are acyclic by the cone identity. We use the following
elementary gluing rule. If two subcomplexes are acyclic, their union
is acyclic if and only if their intersection is. Indeed the cochain
sequence for the union, the direct sum of the two pieces, and their
intersection is short exact, with maps restriction and difference
of restrictions. Surjectivity follows by extending cochains by zero.
The cohomology sequence gives the rule, also for a void complex with
no faces. Induction gives acyclicity of a finite union if every
intersection indexed by a nonempty subfamily is acyclic.

\begin{lemma}[Omissions]\label{lem:ur-omission}
In a general-position configuration let $\{x\},S,G$ be pairwise
disjoint, with $S\ne\varnothing$ and $x\in\conv G$. Then
\[
 \{D\subseteq G:x\in\conv(S\cup(G\setminus D))\}
\]
is acyclic.
\end{lemma}
\begin{proof}
If $S$ represents $x$ the complex is the full simplex on $G$.
Otherwise strict separation gives a nonempty convex domain
\[
 \Omega=\{\ell:\ell(s-x)<0\text{ for all }s\in S\}
\]
of linear forms. The tests $\ell(a-x)<0$, $a\in G$, cover $\Omega$.
Indeed $x$ is a strictly positive combination of an affine basis in
$G$. Nonnegativity on every $a-x$, $a\in G$, would force $\ell$ to
vanish on that translated basis, hence everywhere, contrary to
$S\ne\varnothing$.

Let the \emph{nerve} $N$ consist of the subsets of tests simultaneously
satisfied at some point of $\Omega$. By strict separation the
required complex is
\[
 N^*=\{D\subseteq G:G\setminus D\notin N\}.
\]
The nerve theorem gives $N\simeq\Omega$ since every nonempty
intersection in the cover is convex. Thus $N^*$ is acyclic by
combinatorial Alexander duality~\cite[Theorem~1.1 in the preprint]{BT09}.

We give a direct proof for both $N$ and $N^*$ by induction on the
number of tests, for any nonempty convex domain covered by strict
affine halfspaces. Keep the ground set $G$ fixed, even when only a subset of
the tests is used. The operation $*$ exchanges union and intersection.
If a complex is a cone at $a\in G$, its dual is also a cone at $a$ or
is void, since adjoining or removing $a$ does not change membership.

Select a test $u<0$. Discard it if it is never satisfied. If it
covers the domain, $N$ is a cone, which includes the case of a
one-test cover. Otherwise both sides occur. Write $N$ as the union of
the nerve of all tests on $\Omega\cap\{u<0\}$, a cone, and the nerve
of the remaining tests on $\Omega\cap\{u\ge0\}$. Their intersection
is the nerve of the remaining tests on $\Omega\cap\{u=0\}$: interpolate
between two witnesses to reach the wall, and conversely move a wall
witness slightly toward a point with $u<0$, preserving all the other
strict tests in the face. The nonnegative side and the wall are
nonempty convex domains covered by the remaining tests. Induction
therefore applies to the second piece and to the intersection, and to
both their duals. The gluing rule proves acyclicity of the union; its
reverse proves acyclicity of the intersection of the duals, as required.
\end{proof}

\subsection{Localization at a hull label}

We will repeatedly group faces by the \emph{exact} set of vertices
they use from a specified set of marked vertices. The following
observation describes the elimination we need. Cochains relative to a
subcomplex vanish on that subcomplex; a primitive of $w$ is a cochain
$v$ with $\delta v=w$.

\paragraph{Eliminating a block.}
Coboundary either preserves the marked set or adds one marked vertex.
Suppose a cocycle vanishes on every block indexed by a proper subset
of a marked set $N$.
On the block $N$, put the marked vertices first, with the sign of the
permutation, and strip them off. The result is a cocycle on the
remaining faces: the terms deleting a marked vertex are zero and the
remaining differential is $(-1)^{|N|}$ times the usual one. If this
cocycle has a primitive, restore the prefix with this same factor and
extend by zero on all other blocks. Subtracting its coboundary clears
the block $N$ and can change only strict supersets of $N$. Thus we can
clear blocks in increasing order of size. This works relatively if
the primitives vanish on the prescribed subcomplex. In particular,
when the subcomplex is specified by the marked set alone, its blocks
are already zero and may be skipped.

Apply this observation to $g$ relative to $A\cup B\cup D_0$, with
the negative hull labels marked. For a fixed nonempty $P$, put
\[
 Y=Y_P,\qquad I=F\setminus Y,\qquad
 X=(H\setminus P)\cup I,\qquad e=|X|.
\]
The extreme set $X$ spans the ambient space since the remaining labels
include $F$, an affine basis. Thus $n\le e\le n+2$, and $I$ is
nonempty. The zero condition on $A$ forces the positive prefix $Y$
as well. Strip $P,Y$ in that order. The cochains that remain are
those of the full simplex $\Delta_X$ relative to
\begin{equation}\label{eq:ur-witness}
 G_P=\{D\subseteq X:Z(Y\cup D)\ne\varnothing\}.
\end{equation}
Indeed, deleting a prefix label in $Y$ gives a face in $A$, condition
$B$ gives precisely $G_P$, and $Q=\varnothing$ already implies $B$.
A cochain of degree $n$ now has degree $n-|P|-|Y|=e-n$. Since
$\Delta_X$ is acyclic, the possible obstruction to finding a relative
primitive lies in
\begin{equation}\label{eq:ur-block}
 H^{e-n}(\Delta_X,G_P)\simeq\widetilde H^{e-n-1}(G_P).
\end{equation}
Concretely, take a primitive on the simplex and restrict it to $G_P$.
If this restriction is a coboundary, subtract the coboundary of an
extension of its primitive to obtain a relative primitive. In degree
$-1$ a cocycle on a complex containing a vertex is already zero.

Cover $G_P$ by the individual tests $i\in Z(Y\cup D)$, $i\in F$.
Every piece contains the simplex on $I$, since deleting only inner
labels leaves $H$ available. The piece for $i\in I$ and every
intersection involving it are cones at $i$, by~\eqref{eq:ur-remove}.
The pieces for $y\in Y$ are
\[
 O_y=\{D\subseteq X:y\in\conv(P\cup(X\setminus D))\}.
\]
They are acyclic by Lemma~\ref{lem:ur-omission}, with $S=P$ and
$G=X$, since $X$ represents every $y\in Y$. In particular, the other
labels of $Y$ are unavailable in this test.

Thus $G_P$ is nonempty and connected. The only possible nonzero group
in~\eqref{eq:ur-block} occurs for $e=n+2$, in reduced degree one on
$G_P$. It requires two distinct $y,y'\in Y$ with $O_y\cap O_{y'}$
disconnected. Indeed, if all pairwise intersections are connected,
each new piece meets the preceding union in a connected subcomplex,
as all the intersections contain the simplex on $I$. The cochain
sequence for the union then gives vanishing of first cohomology
inductively.

When $e=n+2$, take a vertex $q$ of such an intersection outside the
component containing $I$. Necessarily $q\in H\setminus P$, and both
$y,y'$ are represented on
\begin{equation}\label{eq:ur-blocked}
 R_q=(H\setminus\{q\})\cup I .
\end{equation}
If an $i\in I$ were redundant in $R_q$, deleting it would preserve
both representations, giving the common edge $\{q,i\}$. Thus $R_q$
is in convex position. Its size is $e+|P|-1=n+1+|P|$, forcing
$|P|=1$.

\begin{proposition}[Coverage of the inner facets]\label{prop:ur-coverage}
In a reversal there is a nonempty $W\subseteq H$ with
$|Y_h|=n-3$ for $h\in W$. For every $x\in F$ there is a $P\subseteq H$
such that
\begin{equation}\label{eq:ur-coverage}
 P\cap W\ne\varnothing,\qquad
 Y_P\subseteq\{x\},\qquad n-3\le |P|\le3 .
\end{equation}
For each $h\in W$ the intersection of two of the corresponding
$O_y$ is disconnected.
\end{proposition}
\begin{proof}
The empty negative block is zero. Each singleton block of $g$ is
therefore a cocycle for its own differential. Take $W$ to consist of
the $h$ for which this particular class at $P=\{h\}$ is nonzero.
We call these hull labels \emph{contributing}.
The preceding argument gives the disconnection and $e=n+2$, hence
$|Y_h|=n-3$.

Clear all blocks disjoint from $W$ in increasing order. At a singleton
the class vanishes by definition; at larger sets the group itself
vanishes. The modified cocycle still evaluates to $g(x*z)$ for every
$x$, since $\partial(x*z)=z$ and the correcting cochain vanishes on
$A\cup B$. Some term of each cone must survive. It has $P\cap W$
nonempty and $U=\{x\}$. Avoiding $A$ gives $Y_P\subseteq\{x\}$, so
$|P|\ge n-3$ by~\eqref{eq:ur-size}. Avoiding $B$ gives
$Z((H\setminus P)\cup\{x\})=\varnothing$. Hence
$P\cup(F\setminus\{x\})$ is in convex position, giving $|P|\le3$.
\end{proof}

\subsection{A common center for equal lists}

Call a pair of disjoint nonempty hull deletions $P,Q$ \emph{critical}
if $|P|,|Q|\le2$ and
\begin{equation}\label{eq:ur-critical}
 Y_P=Y_Q=R,\qquad |R|=n-|P|-|Q|.
\end{equation}
The exact size in this definition is essential: it is the one
degree where a simplex boundary can obstruct a filling.

\begin{proposition}[Common center]\label{prop:ur-center}
If some $c\in F$ belongs to the common list of every critical pair,
there is no reversal. This includes the case of no critical pairs.
\end{proposition}
\begin{proof}
Suppose there is a reversal. Consider the $(n-1)$-cochain
$t(\sigma)=g(c*\sigma)$. The cone identity
and $\delta g=0$ give $\delta t=g$. Thus $t$ is closed on $A\cup B$.
It vanishes on $D_0$, since adjoining a positive inner label preserves
both empty-side conditions. Yet $t(z)\ne0$ by Lemma~\ref{lem:ur-eval}.
We show that these properties are incompatible.

Split $z=z_A+z_B$ at $|P|\le2$ versus $|P|\ge3$. By~\eqref{eq:ur-size}
the first part lies in $A$, the second in $B$. Put
$L=\partial z_A=-\partial z_B$. Each face of $L$ has $|P|\le2$
from the first expression, $|Q|\le n-3$ from the second, and no
inner labels. In particular it lies in the subcomplex
\[
 K=\{\sigma\in A: |P|\le2,\ |Q|\le n-3,\ U\subseteq Y_Q\}.
\]
On $K$, $Z(Q\cup U)=Y_Q\ne\varnothing$ by
\eqref{eq:ur-remove} and~\eqref{eq:ur-size}. Also set
\[
 C=\{\sigma\in A: |P|\le2,\ c\in Z(Q\cup U)\}.
\]
Both $K$ and $C$ lie in $A\cap B$. The condition defining $K\cap C$
within $K$ is simply $c\in Y_Q$.

\paragraph{Primitives on the two sides.}
On $A$, $t$ has a primitive $u$ vanishing where $P=\varnothing$.
Indeed, mark the negative hull labels and eliminate each nonempty
block $P$ as above. Its remaining complex is a cone at any positive
hull label outside $P$, since the defining test for $A$ ignores
$Q$. Such a label exists for every occurring block: $Y_H=\varnothing$
by independence of $F$. Likewise $t$ has a primitive $v$ on $B$
vanishing where $Q=\varnothing$. Mark the positive hull labels;
at a fixed nonempty $Q$ cone at any negative hull label outside it.
The case $Q=H$ cannot occur since $Z(H\cup U)=\varnothing$.
Consequently
\begin{equation}\label{eq:ur-gap}
 t(z)=u(L)-v(L).
\end{equation}
We will show that the $(n-2)$-cocycle $w=v-u$ on $A\cap B$ is a
coboundary on $K$.

\paragraph{First extend across $C$.}
On the part of $B$ with $P=\varnothing$, $v$ is closed because
$t=0$ there. This part is acyclic: cover it by the inner witnesses to
$Z(Q\cup U)\ne\varnothing$. Each intersection indexed by a nonempty
set of witnesses is a cone at any one of them by~\eqref{eq:ur-remove}
and contains the simplex on $F$. Hence $v$ has a primitive there.
Extend that primitive by zero to all faces and subtract its coboundary
from $w$. The resulting cocycle vanishes on the part of $C$ with
$P=\varnothing$, since $u$ vanishes there.

Mark the negatives and eliminate the remaining blocks in $C$.
For fixed $P\ne\varnothing$ the coefficient faces are
$D=Q\cup U\subseteq(H\setminus P)\cup F$ satisfying
$c\in Z(D)$ and $Y_P\not\subseteq D$. Cover them by requiring a
specified $j\in Y_P$ to be missing. In an intersection missing a
nonempty set $J\subseteq Y_P$, cone at $c$ if $c\notin J$; deleting
$c$ does not affect its own representation. If $c\in J$, the
intersection is the omission complex of Lemma~\ref{lem:ur-omission}
with
\[
 x=c,\qquad S=P\cup(J\setminus\{c\}),\qquad
 G=(H\setminus P)\cup(F\setminus J).
\]
Here $S\ne\varnothing$ and $G$ represents $c$ by~\eqref{eq:ur-remove}.
Thus all intersections are acyclic, hence so is the coefficient
complex. The elimination gives a primitive on $C$. Extending it by
zero and again subtracting its coboundary leaves a cocycle on $A\cap B$
vanishing on $C$.

\paragraph{Then extend across $K$.}
Mark all signed hull labels. The blocks with $c\in Y_Q$ are already
zero. In a remaining block put $r=n-|P|-|Q|\ge1$. After removal of
the marked prefix the degree is $r-2$, and the coefficient complex is
\[
 \{U\subseteq Y_Q:Y_P\not\subseteq U\}.
\]
Here $Y_Q\ne\varnothing$. If $Y_P\not\subseteq Y_Q$ the complex is
a simplex; if $Y_P\subsetneq Y_Q$ it is a cone at any element of
$Y_Q\setminus Y_P$. In the remaining case it is the boundary of the
simplex on $R=Y_P=Y_Q$. If $|R|<r$ there are no faces of degree $r-2$.
If $|R|>r$, coning faces of that degree uses at most $r$ vertices
and stays in the boundary, giving a primitive. This includes the
augmented case $r=1$.

Finally $|R|=r$ would give a critical pair. Indeed neither deletion
is empty, since $Y_\varnothing=F$ and $c\notin Y_Q$, and applying
\eqref{eq:ur-size} to the opposite list bounds each deletion by two.
The center hypothesis contradicts $c\notin Y_Q$. This finishes the
elimination on $K$; all corrections were coboundaries. Hence $w(L)=0$
since $L$ is a cycle in $K$. Equation~\eqref{eq:ur-gap} contradicts
$t(z)\ne0$.
\end{proof}

\subsection{Six hull labels: conclusion in dimension five}\label{subsec:ur-six}

\begin{proof}[Proof of Theorem~\ref{thm:unified} for $d=5$]
Suppose there is a reversal and use Proposition~\ref{prop:ur-coverage}
with $n=6$. For each $x\in F$, the set $P$ in~\eqref{eq:ur-coverage}
has size three, and $Y_P=\{x\}$ by~\eqref{eq:ur-size}. Hence the
triples $Y_h$, $h\in W$, cover $F$. Any two intersect in at least
two labels, since their intersection contains the list for the double
deletion.

These triples have a common pair $J$. To see this, choose two distinct
triples $J\cup\{a\},J\cup\{b\}$. A triple missing a member of $J$
would have to contain $a,b$ and one member of $J$. Then a triple
containing $J$ could have no third member outside $J\cup\{a,b\}$,
and all triples would lie in this four-set, contradicting coverage.

For each $j\in F\setminus J$ choose $h_j\in W$ with
$Y_{h_j}=J\cup\{j\}$. This accounts for four distinct hull labels;
call the others $k,l$. The triple $P$ supplied for $x=j$ cannot
contain any $h_{j'}$ with $j'\ne j$, because $j\in Y_P$. Thus
$P=\{h_j,k,l\}$. Both $Y_k$ and $Y_l$ contain all four labels outside
$J$, and both meet $J$ since each meets every $Y_{h_j}$ in at least
two labels.

In a critical pair, a singleton deletion has list size at most four.
It therefore cannot be $\{k\}$ or $\{l\}$, and its list contains $J$.
If both deletions are pairs, their four labels include at least two
of the representatives $h_j$. The common list has size two and is
contained in the intersection of the corresponding triples, so it
equals $J$. Either element of $J$ is now a common center, contrary
to Proposition~\ref{prop:ur-center}. The initial perturbation argument
also covers a nongeneric second realization.
\end{proof}

\subsection{Five hull labels: the two poles}\label{subsec:ur-five}

For $n=5$, a three-element deletion in~\eqref{eq:ur-coverage} can
leave an empty list. We use the disconnected intersection at a
contributing hull label instead.

\begin{proposition}[Two poles and three anchors]\label{prop:ur-poles}
In dimension four a reversal can be relabeled, in both realizations
at once, so that $H=\{0,1,2,3,4\}$, $F=\{5,6,7,8,9\}$, and
\begin{equation}\label{eq:ur-poles}
 Y_3=Y_4=\{8,9\}.
\end{equation}
Moreover
\begin{equation}\label{eq:ur-sorted}
 Z(\{4,5\})=Z(\{4,6\})=\{8\},\qquad
 Z(\{4,7\})\in\bigl\{\{8\},\{9\}\bigr\}.
\end{equation}
\end{proposition}
\begin{proof}
Choose $h\in W$. Now $Y_h=\{y,y'\}$ and the three labels of
$I=F\setminus Y_h$ will be called anchors. Choose $q$ outside the
component of $I$ in $O_y\cap O_{y'}$ as in~\eqref{eq:ur-blocked}.
The set $R_q$ is in convex position and represents both $y,y'$.
Adding the two represented points back does not change the extreme
set, so $Y_q=Y_h$.

For each $a\in I$, at most one of $y,y'$ belongs to $Z(\{q,a\})$.
Otherwise both remain represented even after deleting $y,y'$ by
\eqref{eq:ur-remove}. This gives the common edge $\{q,a\}$, a
contradiction. At least one must remain: the octet $V\setminus\{q,a\}$
has a nonvertex by avoidance, and its inner nonvertices belong to
$Z(\{q,a\})\subseteq Y_q$. Thus two of the three omissions retain
the same witness. Give $h,q$ the labels $3,4$, those two anchors the
labels $5,6$, and their common witness the label $8$. This gives
\eqref{eq:ur-poles} and~\eqref{eq:ur-sorted}. Reordering either
layer changes both normalized signs by the same factor.
\end{proof}

\paragraph{An integral period.}
The second pole can even be chosen to witness a nonzero difference
of path sums. At $h$, the stripped block of $g$ is an integral
relative $2$-cocycle on the seven-vertex simplex $\Delta_X$. Choose
an edge primitive $\eta$ there by coning at a fixed vertex, so $\eta$
is integral. Its restriction to each witness piece of $G_{\{h\}}$
is a gradient. Normalize each potential to zero at the same anchor.
If these potentials agreed at every common vertex, they would glue;
subtracting the gradient of an extension would give a relative
primitive, contrary to $h\in W$. Any intersection involving a witness
in $I$ is a cone containing all anchors, so the discrepancy must
occur between $O_y$ and $O_{y'}$ at a vertex $q$ outside their common
anchor component. For paths $\gamma,\gamma'$ from the same anchor to
$q$ in the respective pieces, the difference
$\sum_\gamma\eta-\sum_{\gamma'}\eta$ is therefore a nonzero integer.
It is independent of the paths and the anchor, since the potentials
agree on the simplex on $I$, and of the primitive, since two simplex
primitives differ by a gradient.

For the finite argument we only need Proposition~\ref{prop:ur-poles}.
In particular, a six-set with root $9$ that omits $4$ must contain
both $5$ and $6$. Two six-sets with roots $8$ and $9$ cannot have a
union omitting $4$ and any one anchor. Indeed a root persists as a
nonvertex in every superset of its six-set. Both restrictions thus
follow from~\eqref{eq:ur-sorted}; no analogous omission condition at
the first pole is assumed.

\section{The two-pole test in dimension four}\label{sec:polar}

We finish the proof using only the two lists and the three mixed
deletions of Proposition~\ref{prop:ur-poles}. This avoids classifying
the possible planar diagrams of the integral period. The remaining
step is finite and computer-assisted.

\subsection{A common choice of labels}
Write $\chi_b(J)$ for the sign of $[H][J]$ in realization $b=0,1$.
For the moment let $\lambda_h(x)$ denote the barycentric coordinate
of $x$ at $h$ in realization zero. All five coordinates of an inner
point are strictly positive. Order $0,1,2$ so that
\[
 \frac{\lambda_0(8)}{\lambda_0(9)}>
 \frac{\lambda_1(8)}{\lambda_1(9)}>
 \frac{\lambda_2(8)}{\lambda_2(9)} .
\]
A tie would give a zero two-row minor and hence a dependent five-set.
For $i<j$ among these labels, replace slots $i,j$ of $H$ by $8,9$.
The normalized sign is positive by this minor. Sorting the replacements
to the end costs $7-i-j$ transpositions, giving
\[
 \chi_0(23489)=+1,\qquad \chi_0(13489)=-1,\qquad
 \chi_0(03489)=+1 .
\]
The exchange of $5,6$ preserves these signs and~\eqref{eq:ur-sorted}.
Use it if needed to arrange $\chi_0(F)=+1$. We make each permutation
in both copies, so a reversal has $\chi_1(F)=-1$.

\subsection{Necessary conditions for a reversal}
Take the two tables of $\binom{10}{5}$ signs in increasing label order.
For each six-set $S$ not containing $H$, use bits $R(S,x)$ for $x\in S$
meaning $x\in\conv(S\setminus\{x\})$, and a bit $N(S)$ meaning that $S$
has a nonvertex. For each octet $O$ not containing $H$ and $x\in F\cap O$
use a bit $A(O,x)$ for the analogous containment in $O$. These bits
are shared because the labeled closures agree. Only the implications
listed below are needed; a satisfying assignment need not represent
points.

\paragraph{Signs and roots.}
The two hull signs are positive, and replacing hull slot $h$ by any
inner point and sorting gives sign $(-1)^{4-h}$ in both copies.
Impose the opposite inner signs and the normalization above.
For $S=\{s_0<\dots<s_5\}$ and $s_j\in F$, let
$L_i=(-1)^i\chi_b(S\setminus\{s_i\})$. If the five $L_i$ with
$i\ne j$ agree then $R(S,s_j)$ holds: the signed minors give affine
dependence coefficients, whose sum is zero, so the omitted sign
is opposite. Conversely a true root has that singleton pattern.
In copy zero enforce the latter implication by reversing $L_j$
and comparing each of the other five positions with position zero
in the modified word.

At a true root the normalized deletion signs agree across the two
copies. Indeed, for a given root, all its supporting bases are connected
by single exchanges, and each consecutive pair of rooted six-sets has
a common deletion bracket. The hull is one such basis for every
inner label. Thus signs propagate from $H$ by the singleton pattern;
see the proof of Corollary~\ref{cor:link} in Section~\ref{sec:closure}
for the exchange argument. In particular $F\cup\{h\}$ cannot be rooted, since deleting
$h$ would give agreement on $F$.

Hull labels cannot be roots. By~\eqref{eq:ur-poles}, roots $5,6,7$
require both poles in their six-set. By~\eqref{eq:ur-sorted}, a root
$9$ requires $4$ or both of $5,6$. For each $a=5,6,7$, forbid a root
$8$ and a root $9$ on two six-sets both missing $4,a$. These exclusions
also apply when the two six-sets coincide.

\paragraph{Octets and hyperplanes.}
In each of the $35$ octets under consideration, require some $A(O,x)$
and some $N(S)$ with $S\subset O$. Require $N(S)$ to imply at least
one $R(S,x)$; also a possible root $R(S,x)$ implies $A(O,x)$ whenever
$S\subset O$. These follow from avoidance, minimal supports and
monotonicity of containment. Octets containing $H$ already have
a nonvertex.

For any four-set $W\subset O$, in either realization, consider
the signs of $[Wz]$ as $z$ runs through $O\setminus W$, using
increasing order on $W$ and appending $z$ last. If $A(O,x)$ holds,
the following four signs must include both polarities:
\[
 \bigl((-1)^{\mathbf{1}_{z=x}}\chi_b(W,z):z\in O\setminus W\bigr).
\]
Indeed, when $x\in W$, an affine form vanishing on $W$ must take both
signs on a minimal support of $x$ off $W$. Such a support has five
points, so it cannot lie in $W$. When $x\notin W$, at least one
support point must have the sign of $x$, giving the assertion after
the indicated sign change. Finally impose every three-term sign test
from~\eqref{eq:gp} in both copies.

\begin{proof}[Conclusion of Theorem~\ref{thm:unified} for $d=4$]
The signs, six-set data and octet bits give respectively $504$,
$205\cdot7$ and $150$ variables. The following counts include repeated
clauses, for instance when a pair of six-sets misses several anchors.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Conditions & Generated clauses & Used in the proof\\\midrule
Hull, one replacement, reversal and normalization & 58 & 55\\
Six-set root exclusions, including the two poles & 2,253 & 1,109\\
Cofactors and agreement at roots & 10,024 & 5,568\\
Six-set and octet coverage, containment & 1,925 & 1,526\\
Hyperplane tests & 42,000 & 12,695\\
Three-term sign tests & 134,400 & 40,693\\\midrule
Total & 190,660 & 61,646\\\bottomrule
\end{tabular}
\end{center}
The selected clauses yield the empty clause by $953{,}194$ binary
resolution steps. The supplement supplies both a generator and a
proof of this finite assertion. The Lean kernel checks the implication
from the hypothetical geometric pair to these very clauses as well
as the resolution proof; see Section~\ref{sec:scope}. Thus no
general-position reversal exists. The reduction at the beginning
of Section~\ref{sec:unified} proves the assertion for arbitrary targets.
\end{proof}

\section{Closure and orientation}\label{sec:closure}

In comparisons in dimension $d$ the two configurations use the same finite label set in $\R^d$. We require general position only of the source unless otherwise stated. We first show why it suffices to retain certain old containments. The target need not be reachable by a deformation. We use the term strict root for the pair $(x,S)$, with $x\notin S$, $|S|=d+1$ and $x$ in the ordinary ambient interior of the simplex on $S$.

\begin{theorem}[Persistence for one root label]\label{thm:pivot}
Let $P$ be a labeled configuration in general position in $\R^d$ and let $x$ be a nonvertex. Write $\mathcal B_x$ for the supports of its strict roots. Let $Q$ be any labeled configuration in the same space in which every $(x,S)$ with $S\in\mathcal B_x$ is still strict. Then, for every $A$ not containing $x$,
\[
 x\in\cl_Q(A)\quad\Longleftrightarrow\quad
 A\supseteq S\text{ for some } S\in\mathcal B_x
 \quad\Longleftrightarrow\quad x\in\cl_P(A).
\]
\end{theorem}
\begin{proof}
By general position and Carath\'eodory's theorem, $\mathcal B_x$ is nonempty and consists exactly of the minimal supports in $P$. For every $S\in\mathcal B_x$ and $y\notin S\cup\{x\}$ there is an $i\in S$ with $S_y=(S\setminus\{i\})\cup\{y\}\in\mathcal B_x$. This follows by prescribing $y$ in Carath\'eodory's theorem for $S\cup\{y\}$~\cite[Proposition~2.1 in the preprint]{Ada14}: general position forces the use of exactly $d$ points of $S$. To see the exchange explicitly, express $p_x,p_y$ by affine coordinates $a,b$ in $S$. Increase $t$ in
\[
 p_x=t p_y+\sum_{j\in S}(a_j-t b_j)p_j
\]
until the first coefficient in the sum vanishes, at $t=\min_{b_j>0}a_j/b_j$. This is positive and finite. Two simultaneous vanishings would put $x$ in the span of at most $d$ others, contrary to general position.

Write $u^S$ for the positive convex representation of $q_x$ on $S$, extended by zeros to all labels other than $x$. If $w$ represents $q_x$ on $A$, then for every old support $S$,
\begin{equation}\label{eq:pivot}
 w-u^S=\sum_{y\notin S\cup\{x\}}
 \frac{w_y}{u^{S_y}_y}\bigl(u^{S_y}-u^S\bigr).
\end{equation}
The two sides agree outside $S$. Their difference represents zero in the independent homogeneous columns on $S$, so is zero. Minimize the linear functional $L(u)=\sum_{j\notin A}u_j$ on the finite list $u^S$. At a minimizing $S$, applying $L$ to~\eqref{eq:pivot} gives $0=L(w)\ge L(u^S)\ge0$. Strict positivity on $S$ forces $S\subseteq A$. The reverse implication follows from retention of this root.
\end{proof}

The exchange argument has a general antecedent. In homogeneous coordinates, negate the column of $x$. A basis not containing $x$ is then $x$-embracing precisely when adding $x$ gives a positive fundamental circuit. In general position these bases are exactly the supports in $\mathcal B_x$. B{\'e}rczi, Knauer, Montejano and N{\'a}dor~\cite[Theorem~1.3 and Corollary~1.5]{BKMN26} prove connectivity by single exchanges, with a distance bound, for arbitrary oriented matroids. The persistence statement also follows from that connectivity in the target: each minimal support extends to an embracing basis, and no exchange can leave the old family. Indeed, from an old basis and a fixed incoming label the positive endpoint is unique, and the retained exchanged simplex realizes it strictly. Equation~\eqref{eq:pivot} gives a direct proof without a connectivity theorem.

\begin{corollary}[Root-linked signs]\label{cor:link}
Let $P$ be in general position in $\R^d$ with at least $d+2$ labels. Join any two deletion brackets from the same rooted $(d+2)$-set. When the hull is a simplex, the resulting graph on the brackets that appear in roots is connected. Its signs are determined by the closure up to global reversal.
\end{corollary}
\begin{proof}
For a fixed $x$, set $Q=P$, fix $C\in\mathcal B_x$ and use $w=u^C$, $A=C$ in~\eqref{eq:pivot}. Starting at any $S\ne C$, at least one exchange strictly reduces the positive mass outside $C$. Thus exchanges connect all supports at $x$. Consecutive rooted sets share a deletion bracket. The outer simplex is a support for every nonvertex, so it connects the graphs. On each rooted set one sign determines the other signs by the singleton condition.
\end{proof}

The graph here is the graph of bases covered by prescribed circuits in Knauer, Montejano and Ram{\'i}rez Alfons{\'i}n~\cite[preprint, p.~6, discussion and proof of Theorem~3.3]{KMR17}, with the rooted circuits prescribed and uncovered bases removed. The sign propagation is the same. It need not reach the inner brackets of Theorem~\ref{thm:inner}. For example, take $F=(1,2,3,7,8)$ in Tanaka's configuration, with the labels of \file{examples/T.json}. For $x=0,4,5,6,9,10,11$ in that order, the smaller part of the affine circuit on $F\cup\{x\}$ has size $3,2,2,2,3,2,2$, respectively, by the alternating minors. Thus no rooted circuit covers $F$.

\begin{corollary}[One moving point]\label{cor:one}
Suppose $d\ge1$ and $P$ is in general position in $\R^d$, has a simplex hull and has at least $d+2$ points. A target $Q$ has the same convex closure as $P$ if and only if every old strict root remains strict. With all but one point fixed at their original positions, the allowed positions form an open convex polyhedron, possibly unbounded. Removing the hyperplanes through $d$ fixed points gives precisely its general-position locus.
\end{corollary}
\begin{proof}
Equality of closures preserves minimal supports; they are independent with all weights positive, since otherwise a smaller support would suffice. Conversely, the old hull remains a simplex enclosing the nonvertices strictly, and Theorem~\ref{thm:pivot} settles their memberships. On a rooted set containing the moving point, deleting that point leaves a constant nonzero determinant. Thus every other deletion sign is prescribed. Each is a strict affine inequality in the moving coordinates. Intersect them over the old roots. General position further requires just the stated hyperplane exclusions. This last arrangement is standard in the study of one-element extensions~\cite{GP25}. Requiring the entire closure to persist also constrains roots in which the moving point is a member of a support.
\end{proof}

For a real arrangement restricted to an open convex set, the chamber graph embeds isometrically in a cube of signs after discarding constant coordinates and identifying repeated hyperplanes~\cite[Section~1.2 and Proposition~2 in the preprint]{BCK18}. The explicit chamber counts below require determining which sign vectors occur.

\begin{proposition}[Inner orientations along a deformation]\label{prop:rigid}
In a general-position configuration avoiding convex $(d+4)$-sets, take any $d+1$ labels $J$ disjoint from five hull vertices. In every realization of the same labeled closure, even a nongeneric one, the points on $J$ are affinely independent.
\end{proposition}
\begin{proof}
In a second realization, suppose a nonzero affine form vanishes on $J$. Change its sign so that at least three of the five hull vertices have nonnegative value. These three vertices together with $J$ had a strict root in the original realization. Its support is still minimal by equality of closures. It thus remains a full-dimensional simplex with the root strictly inside: an affine dependence or a vanishing weight would give a smaller support. The root label belongs to $J$, since the three chosen vertices are extreme. The form is nonnegative on the simplex, hence strictly positive at the root, a contradiction.
\end{proof}
For an extremal configuration Theorem~\ref{thm:main} supplies five hull vertices. Thus all $\binom75=21$ inner signs are invariant along closure-preserving paths, even if mixed brackets vanish. Multiplied by the sign of the ordered hull simplex, these signs are invariant under reflection as well. Continuity alone does not compare different components. Theorem~\ref{thm:inner} does.

\section{An alternative proof in dimension four and sharpness}\label{sec:inner}

The path argument does not compare different connected components. We give a second proof of Theorem~\ref{thm:inner}, independent of the two-pole test, and show that its avoidance hypothesis is sharp. The key is that a disputed sign would already be visible in a restriction to ten labels. In this section $H$ denotes the ordered list of all five vertices of the hull. An \emph{inner} label is any label outside $H$, including the last point of a three-layer configuration.

\subsection{Reduction to two simplices}
Suppose two general-position realizations have the same labeled closure and no convex octet, yet $\chi(H)\chi(F)$ differs between them for some ordered five-set $F$ of inner labels. Here $\chi$ denotes the sign of a bracket. Discard every label outside $H\cup F$. Convex closure restricts by intersecting the old closure of each retained subset with the retained labels. In particular, the five points of $F$ lie strictly inside $H$ in each copy.

Relabel both copies together so $H=(0,\ldots,4)$ and $F=(5,\ldots,9)$. Normalize \emph{each} sign vector to have $\chi_c(F)=+1$, where $c=0,1$. Then $\chi_0(H)=\alpha$ and $\chi_1(H)=-\alpha$ for an unspecified sign $\alpha$. The following consequences give a small refutation.

\begin{enumerate}
\item Every deletion bracket of every rooted six-set has opposite signs in the two copies, by Corollary~\ref{cor:link} applied to the common ten-label closure. In particular, no $F\cup\{h\}$ with $h\in H$ is rooted: the sign on $F$ would then be opposite. Every $H\cup\{i\}$ with $i\in F$ is rooted at $i$. A bracket on $(H\setminus\{h\})\cup\{i\}$, in increasing order, has sign $(-1)^{4-h}\chi_c(H)$ because the replacement coefficient is positive.
\item In any seven-set $Y$, for each $i\in Y$ the number of five-label supports in $Y\setminus\{i\}$ representing $i$ is zero or two. The affine representations on the six labels form a line. Its direction has no zero coordinate since any five homogeneous vectors are independent. If feasible, the nonnegative part is a nontrivial bounded segment: at a feasible point at most one coefficient vanishes, and all coefficients sum to one. Each endpoint has exactly one zero and each point strictly between the endpoints has none. The two endpoints give precisely the two supports.
\end{enumerate}

\paragraph{The side matrices.}
Let $M_c(i,h)$ be the indicator that the coefficient at $i$ in the affine representation of $h$ on $F$ is positive in copy $c$. Since $\chi_c(F)=+1$, Cramer's rule gives the sign of this coefficient as
\[
 (-1)^{i-5}\chi_c(h,F\setminus\{i\}),
\]
where the remaining four labels are increasing. Each row has weight two or three: four hull vertices on one side of the opposite four-set would give a convex octet by Lemma~\ref{lem:sup}. Every column has weight two, three or four. Indeed, its coefficients sum to one; a unique positive coefficient would make the corresponding inner label a root of $F\cup\{h\}$, and five positive coefficients would put $h$ inside $F$. Two rows cannot have the same positive triple $T$: in $F\cup T$ the two corresponding four-sets would be exposed simplices covering $F$.

Rows and columns of $M_0$ may be permuted independently, provided the \emph{same} label permutations are applied to the second configuration. The coefficient signs are invariant under the subsequent re-normalization at $F$, and $\alpha$ is still free. Among the $\binom{24}{5}=42{,}504$ multisets of five rows from twenty allowed masks, $5{,}924$ pass the column and repeated-triple tests. Permuting the five columns gives $82$ orbits:
\[
\begin{array}{c|rrrrr}
\text{orbit size}&10&12&30&60&120\\\hline
\text{number}&2&2&12&40&26 .
\end{array}
\]
We require that the first matrix be one of these representatives, but do not independently sort the second. As a check, the orbit sizes sum with multiplicity to $5{,}924$. The companion expands the actual selectors and verifies disjointness and coverage. The Lean proof needs only coverage. It checks a search tree of $346$ prefixes with twenty possible next rows at each node. A discarded prefix either has no extension satisfying the ordering, triple and column constraints, or admits a certified relabeling that improves the sorted row word for every admissible completion.

\subsection{The supporting-triple rule}
Let $Q$ be any four labels, and for $v\notin Q$ write $s_c(v)=\chi_c(Q,v)$ in this order. If $T\subseteq H\setminus Q$ is a triple with $s_c(h)=e$ for all $h\in T$ and $i\in F\setminus Q$, then
\begin{equation}\label{eq:side3}
 i\in\cl(Q\cup T) \quad\Longleftrightarrow\quad s_c(i)=e.
\end{equation}
On the opposite side $i$ is strictly separated. On the same side, $Q$ forms a supporting tetrahedron of the octet $Q\cup T\cup\{i\}$, while the three points of $T$ are global vertices. Only $i$ can fail to be a vertex, and some point must. In particular each member of $Q$ is a vertex in this latter case.

Let $\delta_Q(v)$ be one if $s_0(v)\ne s_1(v)$ and zero otherwise. For a triple monochromatic in either copy,
\begin{equation}\label{eq:diff}
 \delta_Q(i)\in\{\delta_Q(h):h\in T\}.
\end{equation}
Otherwise the triple remains monochromatic in the other copy, but its side relative to $i$ is reversed, contradicting~\eqref{eq:side3} for the common closure. Taking $Q=F\setminus\{i\}$ gives $\delta_Q(i)=0$. Some triple of the five hull labels is monochromatic, hence the corresponding rows of $M_0$ and $M_1$ cannot be complements.

\paragraph{The finite proof.}
We describe the necessary conditions in the single paired formula. Sentences about an actual membership below specify a valid assignment from a hypothetical real pair. The converse, realizability of arbitrary satisfying assignments, is not needed.
\begin{enumerate}
\item Give each copy its signs and use shared bits for disagreement. The signs on $H,F$ and all four-outer brackets are substituted as above. Impose the side-matrix conditions, including the noncomplementary-row rule and the one disjunction over the first-copy representatives.
\item For every six-set with two to four hull labels choose its true inner root flags. At most one is true. A true flag requires the prescribed singleton cofactor signs in each copy, and opposite signs across copies on all six deletion brackets. For six-sets with one or five hull labels use the constants already justified.
\item For each inner label in a seven-set, impose the zero-or-two support count. Its nonvertex bit is the disjunction over the corresponding six-set flags. In an eight-set take the disjunction over seven-subsets containing that label. These bits are shared because closure agrees. Require at least one inner nonvertex on each of the 35 octets not already containing all of $H$.
\item For $|Q\cap H|\le1$, exclude four further hull labels on a common side and impose~\eqref{eq:side3}, the exposed-vertex implications, and~\eqref{eq:diff}. For $|Q\cap H|=2$, even the other three hull labels cannot all be on one side: the plane would support $H$ while containing two strictly interior points.
\item For $Q\subset F$ and a rooted six-set, evaluation of the affine functional defining $\aff Q$ yields two further tests. If the root is off the plane, one support label has its sign. If the root lies on it, the support meets both open sides since the weights are positive and not all five labels are on the plane.
\item Impose every three-term test~\eqref{eq:gp} in each copy. Constants are substituted and clauses containing a true constant dropped.
\end{enumerate}
The resulting formula has the following sizes. Auxiliary disjunctions are defined in both directions.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Family & Variables introduced & Clauses\\\midrule
Constant, signs and differences &677&901\\
Side matrices and selectors &82&2,216\\
Root data and implications &800&14,550\\
Membership and support counts &570&13,975\\
Supporting faces and triples &0&12,700\\
Positive combinations &0&8,290\\
Quadratic tests &0&132,800\\\midrule
Total &2,129&185,432\\\bottomrule
\end{tabular}\end{center}
The file \file{inner-10/replay.py} reconstructs this formula and checks a reverse-unit-propagation proof of the empty clause with $212{,}774$ additions. Two external LRAT checkers accepted the same proof. A separate program reconstructs the clause multiset, including all selector orbits. This contradicts the existence of the real pair.

\paragraph{Nongeneric targets.}
Now fix a general-position source and any realization of its labeled closure in $\R^4$. The outer simplex remains independent, since its five labels are still a minimal support of a chosen inner label. Proposition~\ref{prop:rigid} gives nonvanishing of the inner bracket. Strict roots persist in a neighborhood of this realization; by Corollary~\ref{cor:one} that neighborhood preserves the closure. Perturb to general position without changing either bracket sign. The preceding proof then applies. This proves Theorem~\ref{thm:inner}, with no path assumption. In particular, in an extremal configuration the relative signs of \emph{all} $21$ inner brackets are determined, including those containing the third-layer label when it exists.

\subsection{Sharpness on ten labels}\label{sec:sharp}
One convex octet suffices to break the ten-label conclusion. Work in the affine chart in $\R^5$ where the coordinate sum is $2{,}400$. Give the first five labels the rows of $2{,}400 I_5$ and the remaining labels the following rows, with $t=-1$ or $+1$:
\[
\begin{array}{c|rrrrr}
5&201&502&497&824&376\\
6&502&198&500&599&601\\
7&498&499&203&377&823\\
8&399&402&399&593&607\\
9&402+t&399&399&607-t&593
\end{array}
\]
All inner coordinates are positive. The determinant of these last five rows is $1{,}555{,}106{,}400t$. Replacing the last column by the sum of all columns and moving it to the front takes four transpositions. The determinant is therefore $2{,}400$ times the homogeneous determinant on the first four coordinates, which is $647{,}961t$. For both choices all $252$ five-row determinants are nonzero, and only this last sign changes. The alternating deleted minors of all $210$ six-sets give the same 53 roots in the two copies. Of the $45$ octets precisely $\{0,1,2,5,6,7,8,9\}$ is convex in either. These small integer checks are reproduced in \file{sharpness/}. In particular the two configurations have the same labeled closure and differ on their inner orientation alone. This example is on ten labels, not a claimed extension to an extremal twelve-point set.

\paragraph{Why the source must be in general position.}
Theorem~\ref{thm:inner} allows a nongeneric target. The same conclusion need not hold if one drops general position of the source. Let $H=(h_0,\ldots,h_4)$ be a simplex. Put
\[
 x_i=(1-u_i)h_i+u_i h_{(i+1)\bmod 4}\quad(0\le i<4),\qquad
 x_4=\tfrac12(x_1+h_4),
\]
where $u_0=t\in(0,1)$ and $u_1=u_2=u_3=1/2$. Only $x_0$ moves. All five nonvertices lie on proper faces, so this is not an example with strictly interior nonvertices.

Each $x_i$ for $i<4$ has the two endpoints of its edge as its unique minimal support. A convex representation of $x_4$ by other labels must use $h_4$ with weight $1/2$ and use the remaining weight to represent $x_1$ on its edge. Its minimal supports are therefore $\{h_4,x_1\}$ and $\{h_4,h_1,h_2\}$. This list determines the closure and is independent of $t$. To leave an octet, delete two labels. The only way to meet all four triples formed by the cycle edges and their respective nonvertices is to delete two opposite cycle vertices. Then the triple $\{h_4,x_1,x_4\}$ remains. Thus no octet is convex.

For $F=(x_0,\ldots,x_4)$ expand the determinant of the barycentric rows in the last column. Only the identity and the four-cycle contribute in the remaining block, with opposite signs. Hence
\[
 \frac{[F]}{[H]}=\frac12\left(\frac{1-t}{8}-\frac{t}{8}\right)=\frac{1-2t}{16}.
\]
In particular $t=1/4$ and $t=3/4$ give opposite relative signs even though the two tested brackets are nonzero in each configuration.

\section{Exact fibers and the order-ideal test}\label{sec:orders}

Fix a labeled closure with simplex hull and normalize the outer bracket to be positive. We first seek \emph{abstract candidates}: signs with the prescribed singleton circuits, no constant-sign circuit, and all three-term sign tests. These are necessary conditions for genuine points. The lower bounds below use coordinates, never the absence of a detected obstruction.

\paragraph{Reduction to local implications.}
Use the connected root graph to fix its signs. Whenever all but one sign in~\eqref{eq:gp} are fixed and one choice of the last sign fails the test, fix it to the other choice. Repeat to stability. A local forbidden pattern on the remaining signs is an assignment on the variables of one test that violates it. Include tests for unintended roots as well as the determinant relations.

\begin{proposition}[An order-ideal certificate]\label{prop:ideals}
Suppose the residual binary forbidden patterns can be made into implications by complementing a fixed subset of the variables. Put $i\le j$ when selecting $j$ forces selection of $i$ by a chain of these implications, allowing the empty chain. Identify any mutually forcing variables. The full candidate family equals the order ideals of this poset if and only if every other forbidden pattern selects some $j$ and excludes some $i\le j$.
\end{proposition}
\begin{proof}
An assignment satisfies the binary constraints precisely when its selected set is downward closed. A partial assignment extends to such a set if and only if the downward closure of the variables prescribed to be selected avoids those prescribed to be absent. This gives both directions.
\end{proof}
This is elementary implication logic; see also~\cite{Wild17}. The practical point is that the last test does not require enumerating all complete assignments. For a forbidden pair $(a,b)$ on bits $i,j$, the bits $s_i,s_j$ indicating complementation must satisfy $s_i\mathbin{\oplus}s_j=1\mathbin{\oplus}a\mathbin{\oplus} b$. Thus one can use graph propagation to find the complementation. Different connected components give independent factors, and their ideal counts multiply. This test concerns sign compatibility; coordinate realizability may impose additional constraints.

\paragraph{Three inputs.}
Let $T$ be the closure of Tanaka's four-dimensional example, $U$ that of row $2{,}045$ (one-based) in \file{fibers-57/witnesses.txt}, reproduced in \file{rays/source-2045.txt}, and $D$ the three-layer closure specified by \file{fiber-D/D.json}. The first four entries of each corpus row are metadata; the remaining 48 are coordinates. The ten-label restrictions in part (1) fix orientations, not positions. For each label $i$ record the number of singleton circuits rooted at $i$. Also record, in sorted order, the numbers of supports containing $i$, one count for each possible root label. The diagonal entry is zero. These signatures distinguish all twelve labels within each system. For $D$ the totals of the support counts alone suffice. Since an order-type equivalence transports the singleton circuits, any such equivalence between realizations of the same labeled closure must use the identity permutation. The same computation supplies the following table; ``rounds'' counts new forced signs per simultaneous propagation round.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Closure&Roots&Linked&Rounds&Free&Candidates&Realized\\\midrule
$T$&251&648&$123+4$&17&630&630\\
$U$&258&659&$122+2$&9&60&60\\
$D$&259&681&$92+7$&12&180&144\\\bottomrule
\end{tabular}
\end{center}

\subsection{Three planar orders explain the factors 3, 10 and 21}
The outer labels for $T,U$ are $0,4,5,9,11$. We make the orientation convention explicit here. In the original coordinates $[0,4,5,9,11]>0$ and $[01234]<0$. The angular orders and signed pairs below use the positive hull convention. The Lean enumeration uses $[01234]>0$, swapping the first two coordinate columns in the original sources. To translate the printed tests, reverse every bracket sign simultaneously. This preserves the products in~\eqref{eq:gp}, the singleton tests and all relative orientations. The free brackets all meet both layers and all meet $\{0,4\}$. In particular the two layers separately and the ten-label restriction obtained by deleting 0 and 4 have fixed order types. We explain the exact products rather than just enumerating the $2^{17}$ or $2^9$ sign choices.

For an increasing triple $J$ take the quotient of the homogeneous five-space by its three rows. Write $u\prec v$ when $[Juv]>0$. A bar reverses a projected vector, not an affine point. In each list below there is an anchor $r$ with $[Jru]>0$ for all listed $u$, so the rays lie in a common open halfplane and $\prec$ is their angular order. The fixed comparisons, including the anchor tests, follow from the propagated signs. The short replay in \file{rays/} verifies them individually.

\begin{enumerate}
\item With $J=249$ and anchor 1, insert $\overline{10}$ into $(\overline5,6)$. This gives three possible positions.
\item With $J=248$ and anchor 7, interleave $(\overline{11},\overline3,0)$ and $(5,10)$, keeping the indicated internal orders. This gives $\binom52=10$ possibilities, equivalently the ideals of a $3\times2$ rectangular poset.
\item For $T$, with $J=013$ and anchor 11, put $a=\overline4$, $b=9$, $c=5$, $d=2$, $x=\overline7$. Omitting $x$ leaves a fixed prefix $(\overline{10},\overline6)$ and a suffix subject to $a\prec c$, $a\prec d$, $b\prec d$. Four further implications give
\[
 a\prec b\ \Longrightarrow\ x\prec b\ \Longrightarrow\ x\prec a,
 \qquad c\prec d\ \Longrightarrow\ x\prec d\ \Longrightarrow\ x\prec c.
\]
For clarity, the following rows give the forbidden pair of signed indices for each implication, and six bracket indices in the product order of~\eqref{eq:gp}. Upon substitution the three terms would have identical signs.
\begin{center}
\begin{tabular}{@{}rrl@{}}\toprule
\multicolumn{2}{c}{Forbidden pair}&Six indices\\\midrule
$-41$&$56$&$6,77,13,56,28,41$\\
$39$&$-56$&$39,111,55,77,56,76$\\
$2$&$4$&$1,17,2,11,4,9$\\
$-4$&$-45$&$4,91,17,55,27,45$\\\bottomrule
\end{tabular}
\end{center}
The suffixes $acbd,abcd,abdc$ each permit at most three gaps for $x$, including gaps in the prefix. The suffix $bacd$ permits five, and $badc$ seven. This gives $3+3+3+5+7=21$. For $U$ only bracket 57 varies in this component, giving at most two choices.
\end{enumerate}
These orders account for all the free signs. The upper bounds are $3\cdot10\cdot21=630$ and $3\cdot10\cdot2=60$. The integer witnesses in \file{rays/} realize the full products: every bracket is nonzero, every six-set has the specified root or no root as required, and no normalized sign word repeats. This also proves sufficiency of the independent choices, which does not follow from counting the projected orders alone. The proof of Theorem~\ref{thm:fib}(1) is complete.

\subsection{A three-layer fiber with an unrealizable slice}\label{sec:three}
The labels in $D$ have layers $\{0,1,2,3,4\}$, $\{5,6,8,9,10,11\}$, $\{7\}$. The ideal certificate gives four disjoint chains. A signed bracket index denotes the Boolean condition that its determinant has that sign. Their lists in increasing poset order are
\begin{align*}
 &(292),\qquad (540,467),\\
 &(-422,668,688,212),\qquad(188,199,186,656,-633).
\end{align*}
Thus a state is specified by the four prefix lengths $(a,b,c,d)$. All $2\cdot3\cdot5\cdot6=180$ states pass the remaining sign tests. However, the $36$ states with $c=4$ cannot occur over the reals. The file \file{fiber-D/GP-products.txt} gives $37$ strict product comparisons with total multiplicity $63$. A row $(m,i,j,k,l)$ means $|[i][j]|>|[k][l]|$ with multiplicity $m$, using one-based bracket indices. Each is checked against the signed terms in~\eqref{eq:gp}. The comparisons use $98$ bracket signs, of which the only variable ones are $212,422,668,688$, all prescribed when $c=4$. Multiplying the comparisons with their indicated multiplicities yields precisely the same monomial on both sides of a strict inequality. The companion verifies every exponent. This excludes the whole slice at once.

\begin{proposition}[Two moving labels]\label{prop:two}
The remaining $144$ order types of $D$ occur with the same ten fixed points. There is a convex region of the two moving positions preserving the entire closure $D$, including on its orientation walls. Its general-position chambers have adjacency graph
\[
 P_2\mathbin{\square}P_3\mathbin{\square}P_4\mathbin{\square}P_6,
\]
where $P_m$ is the path on $m$ vertices and $\square$ denotes Cartesian product.
\end{proposition}
\begin{proof}
The integer certificate \file{fiber-D/D-product.json} lists ten fixed positions, six choices for label 7 and twenty-four for label 8. Direct evaluation of all $792$ brackets at each of the $6\cdot24$ pairs gives the $144$ distinct prescribed states with $c\le3$. The choices for 7 give the last chain; those for 8 give the first three. This proves Theorem~\ref{thm:fib}(2).

Take the product of the convex hulls of the two lists. Both hulls are full-dimensional. Indeed, each list contains five affinely independent points, as can be tested by a single nonzero determinant for each list. Denote the two lists by $u_i$ and $v_j$. For each bracket $B$, separate affinity gives
\[
 B\Bigl(\sum_i\lambda_i u_i,\sum_j\mu_j v_j\Bigr)
  =\sum_{i,j}\lambda_i\mu_j B(u_i,v_j)
\]
whenever the two vectors of weights are convex coefficients. Hence every sign constant on the grid stays strict everywhere in the product. This includes every deletion bracket of every old root. Corollary~\ref{cor:one} now gives the claimed preservation of closure.

Each of the eleven varying brackets involves precisely one mover, so its zero set is an affine hyperplane. No two such hyperplanes coincide: for one mover this follows from independence of every five fixed points, and for distinct movers they involve separate coordinates. Each sign cell in the product is convex, and its representative can be moved slightly into the interior without changing signs. For two cells differing in one sign, the segment between interior representatives crosses the corresponding hyperplane and no other one. At the crossing, a relatively open neighborhood in that hyperplane belongs to both closures. Conversely, two differing signs force the common boundary into the intersection of distinct hyperplanes, of codimension at least two if nonempty. The prefix lengths give the displayed graph.
\end{proof}
This gives a connected region meeting every uniform sign word of $D$ normalized on the hull. Without normalization, reflection already separates the two hull signs. We do not know whether the space of all realizations of $D$ with $[H]>0$, allowing zero mixed brackets, is connected, or whether the realization space of each fixed labeled sign word is connected.

\subsection{One moving label: three versus thirty}
For each label $i$, partition the $144$ words by the brackets avoiding $i$. Any fixed choice of the other eleven points is confined to one such class. Normalization is harmless even when $i$ is an outer label: among the $\binom{11}5=462$ brackets avoiding $i$, at most eleven vary in the normalized fiber. A fixed one prevents opposite normalized deletion words from contributing to the same fixed-eleven problem. The resulting upper bounds, namely the largest class sizes in label order, are
\[
 8,6,6,8,8,4,16,6,24,30,6,12.
\]
For label 9 the positions in \file{fiber-D/D9.json} attain $30$, with states
$\{0,1\}\times\{0,1,2\}\times\{2\}\times\{1,\ldots,5\}$.
The same one-wall adjacency argument gives $P_2\square P_3\square P_5$. This includes the state $1025$ of the source, where we concatenate the four prefix lengths. To compare the same initial order type, replace label 9 of the stored base (state $0021$) with the position indexed by $1025$ in the variants.

With the source coordinates for the other eleven labels fixed, the only cells for label 9 are instead $0025,1025,1125$. To certify this, homogenize the moving coordinates as $(m,u_1,\dots,u_4)$ with $m>0$. Each required bracket sign is a strict linear inequality. For each candidate full word agreeing on the fixed deletion, \file{fiber-D/D-fixed.json} gives either an integer vector satisfying all strict inequalities or a nonzero nonnegative integer combination of the required forms that vanishes identically. The latter is incompatible with a simultaneous strict solution. Corollary~\ref{cor:one} and convexity of each sign cell show that these count precisely the chambers. Thus the number of closure-preserving chambers need not be determined even by the full initial order type. For coordinate dependence in a different chamber complex see De Loera et al.~\cite[Remark~1.2]{DHSS96}. This proves Theorem~\ref{thm:fib}(3).

For comparison, the two-layer closure $T$ has a fixed-eleven example at label 10 with exactly $24$ cells, attaining the upper bound from its deletion classes for that label. Eight necessary strict forms imply another $316$ of the $330$ moving signs. On the remaining six indices, four exclusions leave $2\cdot3\cdot4$ possibilities. The positive combinations and integer witnesses in \file{fibers-57/} certify the count and adjacency graph $P_2\square P_3\square P_4$. The Lean proof obtains the same upper bound by restricting the three sign blocks of $T$ to the six varying brackets containing 10. For a single crossing, the entire segment between the representatives remains inside the closure-preserving domain by Corollary~\ref{cor:one}.

\subsection{Which bracket sizes can change?}\label{sec:sharp-mixed}

For a five-set $S$, call $|S\cap H|$ its outer count. The following statement classifies the counts for which determination is universal. It does not assert that each particular mixed sign is free in a fixed closure.

\begin{corollary}[Sharpness by outer count]\label{cor:boundary}
For either extremal profile, after normalization on $H$, the closure always determines the signs of outer counts $0,4,5$. For each $k=1,2,3$ there are two realizations of the same closure in that profile that differ in exactly one of the $792$ signs, of outer count $k$. Only one point needs to move.
\end{corollary}
\begin{proof}
Count zero is Theorem~\ref{thm:inner}. Count five is the normalization; count four follows by replacing one ordered hull vertex with an interior point of positive barycentric weight and then sorting.

For the other counts the following pairs give exact certificates. In $T$, state 0 is the initial placement of label 10 in \file{fibers-57/move-10.txt} and states $1,2,\ldots$ use successive replacement rows. In $D$, use the four prefix lengths of Section~\ref{sec:three} and the two-mover product there. The last two columns list the one-based bracket index and its five labels in increasing order.
\begin{center}\small
\begin{tabular}{@{}cccrrl@{}}\toprule
Closure & Outer count & States & Mover & Index & Labels\\\midrule
$T$&1&$0,1$&10&57&$0,1,3,7,10$\\
$T$&2&$0,4$&10&619&$2,4,6,9,10$\\
$T$&3&$0,2$&10&609&$2,4,5,9,10$\\\midrule
$D$&1&$0000,0100$&8&540&$1,8,9,10,11$\\
$D$&2&$0000,0001$&7&188&$0,2,6,7,11$\\
$D$&3&$0000,0010$&8&422&$1,3,4,6,8$\\\bottomrule
\end{tabular}\end{center}
The initial positions in this table need not be the original coordinates defining a closure. The program \file{fibers-57/structure.py} checks that the initial placement and the replacements in the first three rows induce $T$. The grid certification in Section~\ref{sec:three} gives the corresponding comparison with $D$. The integer check \file{sharpness/sharp.py} evaluates the entire sign word, root set and layer profile for both endpoints and checks all octets. The one changed bracket cannot be a deletion bracket of an old root by Corollary~\ref{cor:link}. Every other bracket retains its strict sign on the segment between these positions by affinity in the moving point. Thus the entire segment preserves closure by Corollary~\ref{cor:one}, crossing one wall. The wall itself does not count as a uniform order type.
\end{proof}

\section{Verification and remaining questions}\label{sec:scope}
\paragraph{Order-type count.}
The integer corpus contains $4{,}167$ inequivalent $(5,7)$ configurations with $266$ Radon histograms. Here a Radon histogram counts the $1+5$, $2+4$ and $3+3$ partitions of six-sets. To avoid counting the same type from different sources, order labels by the incidence signatures of Section~\ref{sec:orders}, which have no ties in these data. Reorder each bracket with its permutation parity and fix the first sign. The corpus checker includes the diagonal root count in the sorted list as well as in a separate entry. This determines the same ties as a zero diagonal: remove one occurrence of the known root count and insert zero. We use one convention consistently when putting all input families in canonical order and compare all $792$ signs, not merely the histograms. The $630$ and $60$ families overlap the original corpus in $24$ and $6$ words respectively and have different closures. The independent example $W$ in \file{examples/W.json} adds another word. Hence the two-layer count is at least
\[
 4{,}167+(630-24)+(60-6)+1=4{,}828.
\]
The $144$ examples over $D$ and three additional three-layer examples with $255$, $257$ and $258$ roots give $147$ further words. Thus the total is at least $\mathbf{4{,}975}$. This is a lower bound on the number of order types, not a census of extremal configurations.

\paragraph{Local versus global constraints.}
The sample of $4{,}167$ two-layer examples gives $308$ different labeled rooted systems distinguished even after relabeling. It was obtained by local search around Tanaka's example; it is not a random sample. In all $308$ systems the tests in Proposition~\ref{prop:ideals} apply, and all inner signs are fixed. The independent implication check discharges $23{,}509$ residual local exclusions by transitive closure, counting each distinct restricted pattern once within a system and summing over the $308$ systems. Counting the ideals gives $537{,}690$ sign candidates in total; a separate exhaustive computation agrees. Neither number counts realizations. In fact one signed partial order on just $25$ bracket coordinates describes all $308$ abstract fibers by restriction, as shown in Appendix~\ref{sec:common}. In $69$ systems two outer labels meet every bracket varying among the abstract candidates. For $W$ the same procedure gives $28{,}428$ abstract candidates. We do not know the real count for $W$.

\subsection*{What the verification establishes}
There are two proofs of Theorem~\ref{thm:unified}. The common proof in Sections~\ref{sec:unified} and~\ref{sec:polar} uses one new finite refutation in dimension four and none in dimension five. The second proof uses a separate resolution certificate in each dimension. For this proof and the layer exclusions we prove in Lean that a geometric counterexample would yield an assignment satisfying the selected clauses, then derive a contradiction by resolution. The full Boolean inputs are available independently of the translation.

\paragraph{From geometry to clauses.}
For the six-vertex obstruction the kernel checks a reduction to twenty comparison grids, both relative orientations, the common clause families, and the one exceptional sign exclusion. An assignment uses one common interpretation of each variable throughout its case. Auxiliary variables may be renamed, but the renaming is the same for every clause of that case. The direct $(5,5,2)$ proof in Section~\ref{sec:552} has $490{,}839$ clauses. The Lean proof uses the projection argument of Appendix~\ref{sec:project}. The full input has $201{,}391$ clauses; the proof uses $65{,}238$ selected clauses.

For the second proof in dimension four the kernel checks the $82$-representative reduction of Section~\ref{sec:inner} and the correspondence between the paired constraints and the selected clauses. In dimension five the alternative proof uses the signs of the coordinates of the hull vertices in the inner affine basis. It reduces the source array to one of $53$ representatives, applying the same relabeling to the target. The necessary constraints come from the incidence and orientation of minimal supports and from halfspace tests. Of the $116{,}667$ input clauses, $52{,}604$ enter the proof. In both dimensions the passage to an arbitrary second realization is also checked.

\paragraph{From clauses to contradiction.}
We use only source clauses needed in the refutations. In the generated proof terms the kernel checks the inference from the two premises to the resolvent. Concretely, if $A\vee x$ and $B\vee\neg x$ hold, then $A\vee B$ holds, where $A,B$ are disjunctions. A chain of these inferences derives the empty disjunction. The table records the sizes of the selected inputs and resolution traces. The kernel checks the inferences on which the final conclusions depend, not a claim that every line of an external file is needed.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Obstruction & Input clauses & Derived chains & Resolution steps\\\midrule
Six vertices, total over 40 cases &136,172&120,960&931,667\\
Second simplex, projection &65,238&128,602&3,138,785\\
Two poles in $\R^4$ &61,646&44,618&953,194\\
Ten labels, side matrices &126,084&211,763&13,637,870\\
Two copies on twelve labels in $\R^5$ &52,604&144,076&9,407,665\\\bottomrule
\end{tabular}
\end{center}
In the first row a clause used in more than one case is counted once per case. The proof uses $61{,}203$ distinct shared base rows. The side-matrix chain count differs from the $212{,}774$ additions in the distributed trimmed reverse-unit-propagation proof: the translation can replace a clause by a stronger subclause already available, without a new resolution step. The replay programs propose proof terms; the final Lean theorems have no hypothesis about the behavior of a parser, a search program or a SAT solver.

\paragraph{Scope of the formal proofs.}
We use Lean~4.34.1 and a pinned Mathlib revision. The following declarations give the main formal results. The axiom reports for the listed results use at most propositional extensionality, classical choice and the quotient soundness principle.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Conclusion & Lean declaration\\\midrule
Layer classification and attainment & \lean{ES4.layer_classification}\\
Common proof in dimensions four and five & \lean{Unified.geometric_reconstruction}\\
Common proof, arbitrary labels & \lean{Unified.geometric_on_labels}\\
Earlier certificates, two simplices & \lean{Unified.reconstruction}\\
Restriction to arbitrary labels & \lean{Unified.arbitrary_labels}\\
Four-dimensional certificate proof & \lean{R5Pair.inner_reconstruction}\\
Five-dimensional certificate proof & \lean{ESSharp.five_reconstruction}\\
Ten-label sharpness & \lean{R5Sharp.ten}\\
Failure without source general position & \lean{R6Degen.counterexample}\\
Six single-sign changes & \lean{R5Mixed.mixed_pairs}\\
Real fibers of $T,U$ & \lean{ES4TU.exact_fibers}\\
Real fiber of $D$ & \lean{R5Fiber.all_orders_count}\\
Two moving labels, chamber graph & \lean{R6Domains.two_graph}\\
One moving label, maximum & \lean{R6Domains.chamber_maximum}\\
Same initial type, three versus thirty & \lean{R6Domains.chamber_dependence}\\
Moving label 10 in $T$ & \lean{ES4TU.Move10.chamber_count}\\
Order-ideal criterion & \lean{R6Ideal.order_ideal_certificate}\\
Lower bound on extremal order types & \lean{R6Survey.lower4975}\\
Simultaneous order on the sample & \lean{R6Survey.simultaneous}\\
Six marked vertices & \lean{R6Marked.six_marked}\\
Witness count & \lean{R6Marked.marked_count}\\
Five-dimensional upper bound & \lean{R6Marked.convex_nine}\\
Five marked vertices, prescribed $C$ & \lean{R6Projection.five_marked}\\
\bottomrule\end{tabular}
\end{center}
The fiber counts are of \emph{uniform order types}, modulo relabeling and global reversal, not of coordinate placements. For $T,U$ the formal proof bounds three blocks of signs by local exclusions and certifies $630+60$ distinct normalized words within their respective fibers by evaluating all $546{,}480$ determinants. It then identifies the corresponding quotients of the realization spaces. This argument does not require the interpretation by angular order in Section~\ref{sec:orders}. For $D$ the proof checks both the excluded $36$ words and realizations of the other $144$. It proves that only the identity permutation preserves the closure. For the chamber statements, the formal definitions use connected components and affine spans of common boundaries. The companion's proof index distinguishes these statements from the additional numerical diagnostics and alternative arguments.

The formal proof of the $4{,}975$ bound uses a different separation check from the canonical-word calculation. It verifies the strict determinant signs of $4{,}171$ placements in parallel by packing integer columns, with bounds preventing carries between inputs. For each label it counts rooted six-sets at that label, rooted six-sets containing it, and incident $2+4$ circuits. Aggregating the first two counts symmetrically gives a closure invariant; using all three gives an order-type invariant. The proof uses inequality of invariant values to separate examples, not a general converse. The comparison with the archived coordinates is separate from the proof on these explicit inputs.

\paragraph{Formal scope of the deletion proof.}
The two common-proof entries in the table give the result for ordered
blocks and for arbitrary labels. Both include the nonvanishing assertion, and
only the source is assumed to be in general position. The formalization
derives the detector, its support, the relative cochain reductions and
the passage from an arbitrary comparison configuration to a generic
pair. In dimension five \lean{Unified.five_exclusion} closes the
argument by coverage and the common-center obstruction. It does not
call either resolution proof of reconstruction.

In dimension four the simultaneous relabeling is proved by
\lean{Unified.Polar.mk_ordered}. For this single pair the theorem
\lean{Unified.Polar.checked_inputs} establishes the premises needed
by the refutation. The final step, \lean{ES4Resolution.polar.refute},
uses the new resolution trace.
A separate computation of planar orders and triangular disks is included
in the supplement. The kernel verifies the geometric period and the
implications for the listed disk pairs, but not the exhaustiveness of
the program generating those pairs. No part of that enumeration is
needed for the two entry points above.

\paragraph{Independent computational checks.}
We verified LRAT certificates~\cite{LRAT17} with \href{https://github.com/tanyongkiam/cake_lpr/tree/2f20b1486c7c}{\file{cake_lsr}} and \href{https://github.com/arminbiere/lrat-trim/tree/423194927df7}{\file{lrat-trim}} on each of the forty signed grids, both second-simplex encodings and both paired ten-label inputs. The ten-label proof also has a standalone Python replay. A separate twelve-label reduction in \file{inner-12/} uses seven cases for the inner seven-point order type. It does not use the side-matrix enumeration, but only addresses the two extremal profiles. All numerical claims of realizability use exact coordinates. Failure to find a realization or to finish a solver run gives no exclusion.

\subsection*{What the closure determines}
At twelve points the two layer classifications put the inner orientations within reach of the same argument. A reversal must leave traces in the lists of nonvertices after hull deletions. In dimension five the list conditions alone exclude it. In dimension four the proof reduces to a nonzero integral period at two hull labels. Can the geometry of the two omission complexes rule out that period directly, without the finite refutation of Section~\ref{sec:polar}?

There is a related question about mixed signs in dimension five. Let $J$ consist of five inner labels and one hull label. It is disjoint from the other five hull vertices. Proposition~\ref{prop:rigid} therefore gives $[J]\ne0$ in every realization of the same closure. The normalized sign of $J$ is constant on each connected component. Is it constant across components? Theorem~\ref{thm:unified} answers this question for the entirely inner simplex only.

For higher dimensions, set $k(d)=d+1+\lceil(d+1)/2\rceil$. In dimensions four and five this equals $d+4$. The choice has a geometric motivation: if the inner simplex became singular, at least $\lceil(d+1)/2\rceil$ hull vertices would lie on one closed side of a hyperplane through it. As in Proposition~\ref{prop:rigid}, these vertices together with the inner labels would give a convex $k(d)$-set in the source. For which $d\ge6$ does avoidance of this size force equality of the normalized inner signs even across components? Existence of an avoiding source is a separate question. The companion construction \lean{ESSharp.even_source} gives rational nested simplices in every even dimension $d\ge4$. Do such sources exist in every odd dimension $d\ge7$?

Finally, when is the realizable part of an abstract fiber itself an ideal family? The example $D$ loses an entire terminal slice. What conditions on the roots guarantee that the remaining types can be reached within one convex product of moving positions? These questions concern prescribed closure, a different constraint from prescribing the complete oriented matroid or face lattice in realization-space universality theorems~\cite{Mnev88,RGZ95}.

\paragraph{Data and code.}
The accompanying verification material includes coordinates, labeled systems, formula generators, certificates and instructions for replay. The common proof and its finite checks are indexed in \file{research/unified/README.md}. The separate five-dimensional certificate is documented in \file{research/five-lean/README.md}, and the even-dimensional construction in \file{research/sharp/README.md}. The other computational paths, such as \file{inner-10/}, are relative to \file{ES4-review-v2/}. The original formal development starts in \file{ES4-review-v3/lean/} and continues in \file{lean-next/} and \file{lean-v4/}.

\paragraph{Provenance and use of AI}
Junho Yeo supplied the comparison-grid construction, the six-ranking reduction and the initial two-layer fiber data. The corpus in that calculation was generated by varying the coordinates of Tanaka~\cite{Tanaka26}. The author used AI assistants in developing the mathematical arguments, searching for examples, writing and checking code and formal proofs, reviewing the literature and preparing the text.

\appendix
\section{Projection with five marked vertices}\label{sec:project}

The four-dimensional case excludes $(5,5,2)$ in Section~\ref{sec:552}. Projecting homogeneous vectors, rather than points in an affine chart, allows us to retain specified vertices in higher dimension.

\begin{proposition}[Five marked vertices, computer-assisted]\label{prop:five}
Let $d\ge4$. In a general-position set in $\R^d$, let $H$ be five specified vertices, $K$ a disjoint set of $d+1$ labels spanning a simplex, and $a,b$ two further points strictly inside this simplex. For every $C\subset K$ of size $d-4$ there is a convex $(d+4)$-subset of $H\cup K\cup\{a,b\}$ containing $C$ and exactly two, three or four members of $H$.
\end{proposition}
\begin{proof}
Take homogeneous coordinates, express all vectors in the basis $K$, and quotient by the span of $C$. The twelve remaining vectors are in dimension five and every five are independent, since adjoining $C$ gives a basis before projection. No affine-chart assumption on the projected vectors of $H$ is needed. Here $[F,t]$ denotes the determinant of the five quotient vectors with the ordered four labels of $F$ first. For any such $F$, its sign gives, up to a common reversal, the side of $t$ relative to $\aff(C\cup F)$ upstairs. Thus a supporting four-set in a selected eight-set lifts to an exposed simplex whose vertices include $C$. If these faces cover all unmarked labels of the eight-set, we have the desired convex subset: the marked points are vertices in the original space.

Let $I$ consist of $K\setminus C$ and $a,b$. Give $a$ label 0, $b$ label 6 and the five remaining basis labels $1,\ldots,5$. Take the latter as a positively oriented basis. By positive rescaling of coordinates and basis vectors, write $a=(1,1,1,1,1)$ and $b=(r_1,\ldots,r_5)$, with $0<r_1<\cdots<r_5$ after relabeling. A tie contradicts independence. Thus the 21 inner signs are fixed. Sort $H$ weakly by the 35 signs against inner four-sets as before. In the absence of the desired subset, no such four-set has four marked labels on one side.

We keep only the following instances of~\eqref{eq:gp}: the common triple is unmarked and at most three of the four other labels are marked, or the common triple contains one marked label and at most one other label is marked. This leaves $8{,}960$ tests. For each pair of marked labels take the six unmarked labels obtained by dropping one of $2,3,4$ from $I$; for each triple of marked labels take every five unmarked labels. These are $30+210$ selected eight-sets. In each, some unmarked label must belong to no supporting four-set with at most one marked label, by the lifting rule. Encode this by a disjunction of flags, one per unmarked label; a true flag requires both signs among the four remaining evaluations for each tested four-set through that label. Only this implication is used. There are $21+420+350+16\cdot8{,}960+57{,}240=201{,}391$ clauses. The separate refutation in \file{projection-552/} rules out their conjunction.
\end{proof}

Either $K$ together with some three marked points is in convex position or there are at least $d-3$ different witnesses in the proposition. Indeed, in the second case each witness omits a vertex of $K$. For each distinct witness choose one omitted label once and for all. For every $C$ the witness given by Proposition~\ref{prop:five} contains $C$, so its chosen label lies in $K\setminus C$. These five-sets run through all five-subsets of $K$. Thus at most four labels are unchosen, and the number of witnesses is at least $|K|-4=d-3$.

\section{A common order for the sampled closures}\label{sec:common}

In \file{fibers-57/} the seed column of \file{survey.csv} specifies the $308$ reference configurations by their one-based row numbers in \file{witnesses.txt}. Keeping that labeling, we study variation \emph{within} abstract fibers, not the differences between the reference words of different closures. The statement makes no claim about realizability of every candidate.

\begin{proposition}[Simultaneous order on the sample]\label{prop:common}
For each of the $308$ inputs normalize $[01234]$ to be positive. Exactly $25$ bracket coordinates vary in at least one of the abstract fibers. One signing and one partial order on these coordinates work for all $308$ inputs: in each fiber the candidates correspond bijectively to the order ideals of the induced order on the coordinates that vary in that fiber.
\end{proposition}

Here is the order. A positive index denotes a positive determinant, a negative index a negative determinant, with the one-based numbering of Section~\ref{sec:cert}. Write $x\to y$ if selecting condition $x$ requires condition $y$; thus $y\le x$. The following paths list the $24$ cover relations, and $385$ and $516$ are isolated:
\[
\begin{array}{ll}
 45\to -4\to 2\to 47              & -640\to 564\to 581 \\
 -4\to -39\to -56\to -41\to 47   & -640\to -659\to 581 \\
 -56\to -50\to 57                 & 764\to -659 \\
 630\to -557\to -165\to 151       & 764\to 686\to 581 \\
 630\to -608\to 543\to 151        & -619\to 609 \\
 -557\to 543                      &
\end{array}
\]
Take the induced order by restricting the full reachability relation to a particular input.

\begin{proof}
For each input start with its normalized reference word and fix coordinates by the rooted and three-term rules of Section~\ref{sec:orders}. Call the remaining coordinates active. These steps cannot remove a candidate. The union of the active sets is the displayed set of $25$ indices.

Two finite checks establish equality with the asserted family. For necessity, on every input where two comparable coordinates are active the implication between them follows from a three-term test with the other signs fixed, or from a chain of such implications through active coordinates. For sufficiency, consider each original circuit or three-term test separately. Give the active positions in it every possible choice of signs, retaining the reference signs at the other positions. Each choice that fails the test selects one condition but omits a required smaller one. No order ideal can therefore fail a test. Restoring the fixed coordinates and undoing the indicated complements gives precisely the candidates, by Proposition~\ref{prop:ideals}. The empty and full ideals show that every active coordinate really varies.

The Lean certificate packs one bit per input at each bracket position. It checks the forcing steps, both directions of the local tests and the order axioms. The bijection is \lean{R6Ideal.Survey.idealEquiv}. Two files in \file{lean-v4/} connect the order to the data. The first, \file{R6IdealPrinted.lean}, checks the list of signed indices and the covers. The second, \file{check_shared_order.py}, compares the signs to the original integer data and checks the induced orders against the binary exclusions for every input.
\end{proof}

The active sets are even order-convex: if $i$ requires $k$ and $k$ requires $j$, every input on which $i$ and $j$ are active also has $k$ active. This follows by checking that the intersection of the two endpoint activity masks is contained in the intermediate mask, as certified in \file{R6OrderConvex.lean}.

For the common outer set $\{0,4,5,9,11\}$ the four labels $0,4,5,9$ meet every varying bracket in the union. Each is necessary: the only outer label of bracket $4$ is $0$, of $557$ is $4$, of $385$ is $5$, and of $581$ is $9$. Moreover, brackets $57$ and $557$ vary in all $308$ inputs and their only outer labels are $0$ and $4$, respectively. Thus in the $69$ systems of Section~\ref{sec:scope} admitting a two-vertex outer transversal, that pair must be $\{0,4\}$. The fixed labeling is essential to this comparison.

\raggedbottom
\renewcommand{\bibliofont}{\normalfont\normalsize\raggedright}
\urlstyle{same}
\renewcommand{\UrlBreaks}{}
\renewcommand{\UrlBigBreaks}{}
\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}